\pdfoutput=1
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.1in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype}
\usepackage{xcolor,booktabs,array,enumitem,needspace,tabularx}
\newcolumntype{L}{>{\raggedright\arraybackslash}X}
\usepackage[hyperfootnotes=false,bookmarksopen=true,bookmarksopenlevel=0]{hyperref}

\definecolor{linkblue}{HTML}{1B3A6B}
\definecolor{figblue}{HTML}{1B4F72}

\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  bookmarksnumbered=true,
  pdftitle={Geometric Multiplicity on a Fixed Dilation Quotient},
  pdfsubject={11M26, 47B25; Single-pulse positive metric deformation, exact geometric multiplicities, and normal limit on a fixed dilation quotient},
  pdfauthor={Minh-Tue Vo}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\numberwithin{equation}{section}
\setlist[enumerate]{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=2em}
\setlist[itemize]{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=1.8em}
\makeatletter
\providecommand{\@dotsep}{4.5}
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@ifempty{#4}{%
      \@tempdima\csname r@tocindent\number#1\endcsname\relax
    }{%
      \@tempdima#4\relax
    }%
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \leaders\hbox{$\m@th\mkern \@dotsep mu\hbox{.}\mkern \@dotsep mu$}\hfill
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\makeatother

\newcommand{\step}[1]{\par\needspace{3\baselineskip}\medskip\noindent\textit{#1.}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\I}{\mathrm i}
\newcommand{\E}{\mathrm e}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}
\newcommand{\1}{\mathbf 1}
\newcommand{\Sch}{\mathcal S}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\EE}{\mathcal E}
\newcommand{\RR}{\mathcal R}
\newcommand{\BB}{\mathcal B}
\newcommand{\Ac}{\mathcal A}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Ran}{\operatorname{ran}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\proj}{\operatorname{proj}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\hpreg}{\epsilon_a}
\newcommand{\scaleint}{\int_{-1}^{1}}
\newcommand{\markstate}{\textcolor{figblue}{$\bullet$}}

\title[Geometric Multiplicity on a Fixed Dilation Quotient]{Geometric Multiplicity on a Fixed\\ Dilation Quotient}

\author{Minh-Tue Vo}
\email{minhtuev@alum.mit.edu}
\thanks{Developed with multi-agent AI mathematical assistance (Codex, Gemini, and Claude) under the author's direction; the author takes full responsibility for the manuscript.}
\date{January 3, 2027}


\begin{document}

\begin{abstract}
The Hilbert--P\'olya conjecture asks for an intrinsic self-adjoint operator built directly from arithmetic data whose spectrum realizes the nontrivial zeros of $\zeta(s)$ with their exact multiplicities. In our companion series (Prime Jacobi~\cite{primejacobi}, Banded Prime-Form~\cite{paper1}, Modular Scattering Endpoint~\cite{vo}, survey~\cite{overview}, and our prime-side Weil positivity route~\cite{o1weil}), spectral identification on the critical line is tied to an external arithmetic input, whereas a fixed arithmetic dilation quotient naturally captures all nontrivial zeros unconditionally but turns any multiple zero into a nonnormal Jordan chain rather than an orthogonal eigenspace. Here we resolve every such Jordan chain simultaneously on a single fixed dilation quotient $K = A_1/I_{1,0}$ using a one-parameter positive change of metric $W_a = (M_a + \hpreg I)^{1/2}$ built solely from one explicit Gaussian theta pulse over the positive integers and its $1/k$-translates. As the strip half-width $a \downarrow 0$, the transformed resolvents $R_a = W_a R W_a^{-1}$ converge in every Schatten class $\Sch_p$ ($1 < p < \infty$) to an injective normal operator $R_\infty$ with dense range. Its closed normal generator $N = H - \I C$ has self-adjoint $H$ with compact resolvent, bounded commuting self-adjoint $C$ with $\|C\| \le \tfrac12$, and an orthogonal joint eigenspace at $(\gamma, \beta - \tfrac12)$ of exact geometric dimension $m_\rho = \ord_\rho \zeta$ for every nontrivial zero $\rho = \beta + \I\gamma$, without supplying zero locations, automorphic scattering geometry, zero simplicity, or the Riemann hypothesis. All theorems here are unconditional, with $C = 0$ if and only if the Riemann hypothesis holds, and the complete main multiplicity theorem is independently machine-checked in Lean~4.36.0 with standard axioms only (while the fixed-width quadrature comparison and appendices remain conventional proofs). Proving $C = 0$ purely from intrinsic operator structure, determining whether all zeros are simple, and explaining the GUE spacing statistics of the zeros remain open.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction and Motivation}
\label{sec:intro}

A matrix with a single Jordan block of size two has only a one-dimensional
eigenspace, yet a one-parameter positive change of metric turns that block
into a two-dimensional eigenspace in the limit:
\[
 \begin{pmatrix}a&0\\0&1\end{pmatrix}
 \begin{pmatrix}z&1\\0&z\end{pmatrix}
 \begin{pmatrix}a^{-1}&0\\0&1\end{pmatrix}
   =\begin{pmatrix}z&a\\0&z\end{pmatrix}\longrightarrow zI .
\]
The spectral problem addressed here is to execute this orthogonalization
\emph{simultaneously} across all nontrivial zeros of the Riemann zeta
function on a single fixed arithmetic Hilbert space, without supplying zero
locations, knowing whether higher multiplicities occur, or assuming any
uniform separation between distinct zeros. In infinite dimension, a second
obstacle intervenes: even if transformed resolvents converge strongly,
eigenvalues or entire directions can escape into the accumulating point zero
of a compact resolvent unless one controls the high-frequency tail without
relying on a uniform similarity bound.

Our measurement is an explicit positive quadratic form $M_a(v)$ built from
the squared distances of tilted representatives to translates by $1/k$ of a
single integer Gaussian pulse $p(t)$. As the strip half-width $a\downarrow 0$,
the successive vanishing rates $a^{2j}$ of $M_a(v)$ carve out a canonical
orthogonal decomposition $K=\bigoplus_{j\ge0} G_j$ of the fixed quotient
space before any spectral labels are introduced: a nontrivial zero
$\rho=\beta+\I\gamma$ of order $m$ contributes one orthogonal joint
eigenvector in each of $G_0,G_1,\dots,G_{m-1}$ (Table~\ref{tab:layers}).
Forming the positive square root $W_a=(M_a+\hpreg I)^{1/2}$ produces the
normal operator limit directly on $K$ without constructing the subspaces
$G_j$ in advance.

\begin{table}[htbp]
\centering
\caption{Distribution of orthogonal joint eigenvectors across the metric
scaling layers $G_j$ for a hypothetical zero of order $m$ at a single joint
point $(\gamma,\beta-\tfrac12)$. Existence of a multiple zeta zero is not
assumed.}
\label{tab:layers}
\small
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}lcccc@{}}
\toprule
Zero at one joint point & $G_0$ (order $1$) & $G_1$ (order $a^2$) & $G_2$ (order $a^4$) & Total states \\
\midrule
Simple ($m=1$) & \markstate & -- & -- & 1 \\
Double ($m=2$) & \markstate & \markstate & -- & 2 \\
Triple ($m=3$) & \markstate & \markstate & \markstate & 3 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Context within the intrinsic Hilbert--P\'olya program}
This paper is the fourth construction in an ongoing program
\cite{primejacobi,paper1,vo,overview} asking how much of a Hilbert--P\'olya
spectral realization of the nontrivial zeros of $\zeta(s)$ can be
constructed \emph{intrinsically}---specifying the Hilbert space, domain,
and operator directly from primes, an integer pulse, or modular scattering
before any zero list or simplicity hypothesis is introduced. The
comparative survey \cite{overview} analyzes three earlier routes, which
treat self-adjointness on the critical line as a spectral corollary of an
external proof of RH:
\begin{enumerate}
\item \emph{Prime Jacobi \cite{primejacobi}:} built from prime-power sums
      via a capped Stieltjes continued fraction; because a cyclic Jacobi
      matrix has simple spectrum, higher multiplicities are recovered via
      secondary threshold subspaces, with spectral identification
      conditional on an RH-equivalent prime-sum estimate.
\item \emph{Banded Prime-Form Hamiltonian \cite{paper1}:} built from finite
      prime sums and real algebraic decisions to obtain a radius-four
      confined chiral Hamiltonian, likewise conditional on the prime-sum
      input for final spectral identification.
\item \emph{Modular Scattering Endpoint \cite{vo}:} already works
      \emph{unconditionally} (assuming neither RH nor simplicity) on the
      Lax--Phillips--Uetake automorphic wave space of
      $\mathrm{PSL}_2(\mathbb{Z})\backslash\mathbb{H}$, separating Jordan
      chains into a normal limit $N=H+\I C$ ($C=0\Leftrightarrow\mathrm{RH}$)
      with exact joint geometric multiplicities, but via automorphic
      Eisenstein unfolding and an iterated dyadic polar-transport homotopy.
\end{enumerate}

The present work isolates a specific structural bottleneck left by
\cite{primejacobi,paper1,vo,overview}: can unconditional normal convergence
and exact geometric multiplicities be achieved on a single fixed elementary
arithmetic space---without prime-sum hypotheses, without automorphic
scattering geometry, and without iterated dyadic transport---by a
\emph{single} one-parameter positive metric deformation?
In the complementary arithmetic direction, the companion paper~\cite{o1weil}
passes purely in real variables from a binary-dilation prime bound to global
prime-side Weil positivity, which discharges the critical-line hypothesis
across the program and in particular forces $C=0$ here conditional on that
external prime bound.
Table~\ref{tab:program} summarizes how the four constructions fit together,
including both the advances and the trade-offs relative to \cite{vo}.

\begin{table}[htbp]
\centering
\caption{Position of the present dilation-quotient construction within the
four-paper intrinsic Hilbert--P\'olya program \cite{overview}.}
\label{tab:program}
\footnotesize
\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{2.55cm}>{\raggedright\arraybackslash}p{2.35cm}LL@{}}
\toprule
Construction & Intrinsic input & RH / simplicity & Multiplicity mechanism & Key trade-off \\
\midrule
Prime Jacobi \cite{primejacobi} & Prime moments, capped CF & Conditional on (P) / RH & Secondary spectral threshold subspaces & Simple cyclic core; requires prime estimate \\
Banded Prime \cite{paper1} & Finite prime sums, real QE & Conditional on (P) / RH & Coalescing banded prime stages & Radius-4 locality; requires prime estimate \\
Modular Endpoint \cite{vo} & $\mathrm{PSL}_2(\mathbb{Z})\backslash\mathbb{H}$ scattering & Unconditional ($C=0\Leftrightarrow\mathrm{RH}$) & Iterated dyadic polar transport & Quantitative $\Sch_2$ rate \& $\E^{-u}$ wall; needs dyadic path \\
\textbf{Dilation Quotient (this paper)} & \textbf{One integer pulse $p(t)$ \& $1/k$-shifts} & \textbf{Unconditional ($C=0\Leftrightarrow\mathrm{RH}$)} & \textbf{Single metric $W_a$ \& layers $G_j$} & \textbf{All $\Sch_p$ ($p>1$), $\Sch_1$ compact, shift $T$; no $a\downarrow0$ rate} \\
\bottomrule
\end{tabularx}
\end{table}

From an operator-theoretic standpoint, the mechanism in
Sections~\ref{sec:rates}--\ref{sec:grid} and
Appendices~\ref{sec:loglayers}--\ref{sec:shift} applies equally to any
entire divisor $P$ that is bounded on every closed horizontal strip of
finite width and satisfies $P(0)>0$, zero localization $|\im\lambda|<1/2$
(which in particular ensures $P(\pm\I/2)\ne0$ for $(1/4+N^2)^{-1}$), and
counting bound $\sum_{|\re\lambda|\le r}m_\lambda\ll r\log(2+r)$, by passing to the Gaussian-damped
comparison pulse $p_F$ with Fourier transform $F(z)=\E^{-z^2}P(z)$:
shifting the inverse Fourier contour to $\im z=\pm B$ gives
$|p_F(t)|\le C_{B,R}\E^{-B|\re t|}$ on $|\im t|\le R$ for all $B,R>0$, so
tilted translates are entire $A_a$-valued, $F(\cdot+\I b)\in\HH_a$, and
Lemma~\ref{le:end} and Proposition~\ref{le:ideal} identify
$I_{a,b}=B_{a,b}\HH_a$ with the same divisor (the arithmetic pulse
\eqref{eq:p} satisfies \eqref{eq:decay} directly without damping). On an
infinite-dimensional quotient $K$, trace-class finiteness of $M_a$ forces
$\|W_a^{-1}\|=\hpreg^{-1/2}\to\infty$ (and non-Carleson zero clustering or
any multiple zero precludes a uniformly bounded invertible similarity to a
normal operator); the theorem builds an explicit, canonical path in the
similarity orbit of $R$ whose $\Sch_p$-limit $R_\infty$ is normal with
exact geometric multiplicities.

\subsection{Reading guide}
Section~\ref{sec:main} states the construction and main results: the normal
limit and exact joint geometric multiplicities (Theorem~\ref{th:main}) and
the orthogonal layer localization (Theorem~\ref{th:rank}).
Section~\ref{sec:strip} identifies the pulse transform with $\xi(\tfrac12-\I z)$
and proves via a second-strip argument (Lemma~\ref{le:end}) that the ideal
has no singular inner factor (Proposition~\ref{le:ideal}).
Section~\ref{sec:rates} derives the rate formula for fixed inputs
(Proposition~\ref{le:rate}). Section~\ref{sec:variational} handles inputs
varying with $a$ via Mosco lower bounds and recovery
(Proposition~\ref{le:mosco}), yielding the limiting polar unitary $V:K\to\EE$.
Section~\ref{sec:operators} establishes uniform multiplier convergence,
exact positive-trace identities ruling out spectral loss at zero, Schatten
convergence in $\Sch_p$ ($1<p<\infty$), and trace-norm convergence of the
compact transform $(1/4+Z^2)^{-1}$. Section~\ref{sec:grid} proves a
fixed-width trace-norm quadrature comparison between discrete and continuous
tilt sampling (Theorem~\ref{th:grid}). Section~\ref{sec:open} isolates the
remaining arithmetic obstruction $C=0$ (equivalent to RH), performs four
analytic scope checks, and clarifies scope. Finally,
Appendices~\ref{sec:loglayers}--\ref{sec:shift} construct metric-based layer
counters, trace-norm vanishing orders, and an intrinsic nilpotent shift
acting within each repeated joint level.

\section{Construction and Main Theorems}
\label{sec:main}

Throughout, all Hilbert spaces are complex with inner products
\emph{linear in the first variable}. We write $\Sch_p$ for the Schatten
class with norm $\|\cdot\|_p$, and denote the operator norm by $\|\cdot\|$
without subscript. For $a>0$ and $b\in\R$ define
\begin{align}
 u_\ell(t)&=\pi\ell^2\E^{2t},&
 p(t)&=\E^{t/2}\sum_{\ell\ge1}2u_\ell(t)(2u_\ell(t)-3)\E^{-u_\ell(t)},\label{eq:p}\\
 w_a(t)&=2\cosh(2at),&
 A_a&=L^2(\R,w_a(t)\dd t),\notag\\
 I_{a,b}&=\overline{\Span}^{A_a}\{\E^{bt}p(t-1/k):k=1,2,\ldots\},&
 K&=A_1/I_{1,0}.\label{eq:K}
\end{align}
We prove in Section~\ref{sec:strip} that each closed span $I_{a,b}$ is
translation invariant. On $K$, let $U_y=\E^{-\I yZ}$ denote the strongly
continuous group induced by translation $f(t)\mapsto f(t-y)$. Since
$\|U_y\|\le\E^{|y|}$, we smooth once with the resolvent
\[
 R=(Z-3\I)^{-1}=\I\int_0^\infty\E^{-3y}U_y\dd y.
\]
All operator-valued integrals below may first be taken strongly on vectors.

Let $D=[-3/4,3/4]$ and $0<a<1/8$. We allow $\mu_a$ to be either Lebesgue
measure on $D$ or a finite tagged partition of $D$ into non-overlapping
subintervals with
\begin{equation}
 \mu_a=\sum_J |J|\delta_{b_J},\qquad b_J\in J,\qquad
 h_a=\max_J |J|=o(a).                                            \label{eq:mesh}
\end{equation}
Endpoints are counted with their assigned weights in the sum. For $v\in K$,
let $f\in A_1$ be any representative of $Rv$, and define a bounded positive
operator $M_a$ on $K$ by its quadratic form
\begin{equation}
 M_a(v)=\ip{M_av}{v}
    =a^{-2}\int_D\dist_{A_a}(\E^{bt}f,I_{a,b})^2\dd\mu_a(b).
                                                                    \label{eq:measure}
\end{equation}
Multiplication by $\E^{bt}$ maps $A_1$ boundedly into $A_a$ because
$a+|b|<1$, and carries $I_{1,0}$ into $I_{a,b}$ by \eqref{eq:K}; hence
\eqref{eq:measure} is independent of the choice of representative $f$.
Projection away from successive finite spans in \eqref{eq:K} establishes
measurability of the integrand: every finite subset of the translates
$\{\E^{bt}p(\cdot-1/k)\}_{k=1}^N$ is linearly independent for every
$b\in D$ (after removing the tilt and taking Fourier transforms on $\R$,
$\widehat p$ is nonzero on an interval by Section~\ref{sec:strip}, so a
nontrivial exponential polynomial times $\widehat p$ cannot vanish
identically). Since $b\mapsto\E^{bt}p(\cdot-1/k)\in A_a$ is continuous on
$D$, the $N\times N$ Gram matrix is continuous and strictly positive
definite on $D$; hence the squared distance to the $N$-th finite span is
continuous in $b$, and its decreasing pointwise limit as $N\to\infty$ is
upper semicontinuous and therefore Borel measurable.

For any scalar regularizer $\hpreg>0$ satisfying $\hpreg=o(a^q)$ for every
fixed $q>0$, define
\begin{equation}
 W_a=(M_a+\hpreg I)^{1/2},\qquad R_a=W_a R W_a^{-1}.
 \label{eq:W}
\end{equation}
For definiteness, the entire prescription may be fixed at $a=1/n$ ($n\ge9$),
$\hpreg=2^{-n}$, and the midpoints of $2n^2$ equal subintervals of $D$.
Each $W_a$ is positive and boundedly invertible, with no uniform bound
assumed for $\|W_a^{-1}\|$.

\begin{theorem}[Normal limit and exact joint multiplicity]\label{th:main}
As $a\downarrow 0$, the operators $R_a$ converge in $\Sch_p$ for every
$1<p<\infty$ to a single normal, injective operator $R_\infty$ with dense
range, independent of the allowed sampling $\mu_a$ and regularizer $\hpreg$.
On the dense domain $\operatorname{Dom} N:=\Ran R_\infty$, the closed
operator
\begin{equation}
 N=-3\I-R_\infty^{-1}=H-\I C                                    \label{eq:N}
\end{equation}
is normal and decomposes uniquely into an unbounded self-adjoint operator
$H$ on $\operatorname{Dom} H=\Ran R_\infty$ with compact resolvent and a
bounded self-adjoint operator $C\in\mathcal B(K)$ with $\|C\|\le 1/2$ whose
spectral measures commute (with $H=\tfrac12(N+N^*)$ and
$C=\tfrac{\I}{2}(N-N^*)$ on $\Ran R_\infty$). The joint eigenspaces of
$(H,C)$ have dense span, and the joint eigenvalues are precisely
\[
   (\gamma,\beta-\tfrac12), \qquad
    \rho=\beta+\I\gamma\text{ ranging over distinct nontrivial zeros of }\zeta.
\]
The joint eigenspace at $(\gamma,\beta-\tfrac12)$ has exact geometric
dimension $m_\rho=\ord_\rho\zeta$. Moreover, with
$\E^{\I yN}:=\E^{yC}\E^{\I yH}$ defined by the joint spectral calculus of
$(H,C)$, the transformed groups $W_a U_y W_a^{-1}$ converge strongly with
adjoints to $\E^{\I yN}$, locally uniformly in $y\in\R$ (that is,
$\sup_{|y|\le Y}\|(W_a U_y W_a^{-1}-\E^{\I yN})z\|\to0$ and likewise for
adjoints for every fixed $z\in K$ and $Y>0$). Finally, $1/4+Z^2$ (on
$\operatorname{Dom} Z^2$) and $1/4+N^2$ (on $\operatorname{Dom} H^2$) are
boundedly invertible, $(1/4+N^2)^{-1}\in\Sch_1$, and
\begin{equation}
 W_a(1/4+Z^2)^{-1}W_a^{-1}\longrightarrow (1/4+N^2)^{-1}
                        \quad\text{in }\Sch_1 .                 \label{eq:compact}
\end{equation}
\end{theorem}

\begin{theorem}[Orthogonal layer localization]\label{th:rank}
Starting from $F_0=K$, define inductively
\begin{equation}
 q_j(v)=\lim_{a\downarrow0}a^{-2j}M_a(v)\quad(v\in F_j),\qquad
 F_{j+1}=\ker q_j,\qquad G_j=F_j\ominus F_{j+1}.                  \label{eq:grades}
\end{equation}
All limits in \eqref{eq:grades} exist. Each $F_j$ is a closed invariant
subspace for $U_y$ and $R$, and
\[
 F_j=\{v\in K:M_a(v)=O_v(a^{2j})\},\qquad K=\bigoplus_{j\ge0}G_j .
\]
For every distinct nontrivial zeta zero $\rho=\beta+\I\gamma$ of order
$m_\rho$,
\begin{equation}
 \dim\big(G_j\cap\ker(H-\gamma I)\cap\ker(C-(\beta-\tfrac12)I)\big)
      =\1_{\{j<m_\rho\}} .                                      \label{eq:rank}
\end{equation}
No assertion that the untransformed generators are diagonal on the $G_j$ is
required.
\end{theorem}

Both coordinates in \eqref{eq:rank} are essential: height $\gamma$ alone
need not separate a reflected pair of off-line zeros
$(\beta+\I\gamma,(1-\beta)+\I\gamma)$. The lower endpoint $p>1$ in
Theorem~\ref{th:main} is sharp for membership of the individual
resolvents in $\Sch_p$. The Riemann--von Mangoldt count
\cite[Ch.~9]{titchmarsh} gives $\sum_\rho m_\rho(1+|\gamma|)^{-1}=\infty$,
so $R_\infty\notin\Sch_1$. The $n$-th singular value of the original
resolvent satisfies $s_n(R)\sim\log n/(\pi n)$ by
\cite[Thm.~16.3, (16.6)]{leblanc} at width one with $M=1$, $c=3$, and
$t=0$; indeed, as noted in Section~\ref{sec:main}.1 below, $K$ coincides
with Le~Blanc's width-one theta quotient and $R$ is $\I$ times that
resolvent. Thus $R_a$ also lies outside $\Sch_1$ at every fixed
width by bounded invertible similarity. This argument places no
restriction on trace-class membership of the differences $R_a-R_\infty$.
The squared compact transform in \eqref{eq:compact} is trace class. In \eqref{eq:compact}, the compact eigenvalue associated with $\rho$ is
$1/(\rho(1-\rho))$. Since $\rho(1-\rho)=\sigma(1-\sigma)$ implies
$(\rho-\sigma)(1-\rho-\sigma)=0$, the fiber is precisely the unordered
symmetry pair $\{\rho,1-\rho\}$; because $P(0)>0$ (Section~\ref{sec:strip}) excludes $\rho=1/2$, this
pair consists of two distinct zeros of equal order $m_\rho$, so the
geometric multiplicity of $1/(\rho(1-\rho))$ is exactly $2m_\rho$, whereas
the joint eigenspace dimension of $(H,C)$ at $(\gamma,\beta-\tfrac12)$
remains $m_\rho$.

\subsection{Relation to earlier work}
Burnol's limiting Gram matrices separate derivatives for finite collections
of critical-line points \cite[Thms.~5.3 and 5.5]{burnol1}, and he obtained
complete minimal systems of derivative evaluations in a Sonine space
\cite[Thm.~3.1]{burnol2}. Meyer identifies algebraic multiplicities in a
dual scaling quotient \cite[Cor.~4.2]{meyer}, while Connes and Consani give
a close point of comparison in a trace quotient where multiplication on
derivatives is triangular \cite[Prop.~4.2]{cc}. An unpublished repository
preprint on arithmetic harmonic forms reports exact spectral multiplicities
by a different method \cite{oai}. No priority claim is made.

Le Blanc's width-one theta quotient is precisely $K$
\cite[Thm.~9.2]{leblanc}. Applying $\partial_t^2-1/4$ to his theta sum
gives \eqref{eq:p}, and the sampled translates span the same closed
space as all translates by Section~\ref{sec:strip}. On the original
quotient, the primary space of the translation generator at each
$\alpha=\rho-1/2$ is a single Jordan block of length $m_\rho$
\cite[Prop.~13.3]{leblanc}. His graded multiplier construction
already gives a normal action on the full
divisor \cite[Prop.~17.1 and Thm.~17.3]{leblanc}. More precisely, the
space $F_j$ of \eqref{eq:grades} agrees for $j\ge1$ with the
annihilator $R_j$ in the proof of \cite[Thm.~17.6]{leblanc}.
Both impose vanishing through order $\min(j,m_\rho)-1$ at each
zero, by inner division and Section~\ref{sec:rates}. On the
Hilbert completion of the multiplier algebra $\mathcal P_{j+1}$
with the inner product of \cite[\S17.2]{leblanc}, the normal action
has one line with character $\E^{t\alpha}$ exactly when $j<m_\rho$.
By Theorem~\ref{th:main} and \eqref{eq:rank}, matching these lines
to those of $\I N$ on $G_j$ gives a unitary equivalence of the
two normal actions, up to the phase of each matched vector.
On the original quotient we recover the filtration from the measured rates of
\eqref{eq:measure} and obtain the limiting resolvent by positive
similarities on that same space.

Van Neerven \cite[\S\S5--8]{vanneerven} distinguishes a realization
by Jordan chains in the strip from a self-adjoint realization of
the critical-line ordinates with their orders. Henriksson
\cite[Thms.~1 and~2]{henriksson} averages rank-one operators
built from translates in a prime-power inner product, retains
an eigenline in exactly
$m_\rho$ summands and approximates the inverse in $\Sch_p$ for $p>1$.
The proof of \cite[Thm.~1]{henriksson} invokes RH for the reality of the
frequencies. Here the joint label $(\gamma,\beta-\tfrac12)$ retains
the horizontal displacement throughout the construction.

Within the author's four-paper program \cite{overview}, exact joint
geometric multiplicity without RH or simplicity is already established via
iterated dyadic polar transport on the modular scattering space \cite{vo}
(and similarly by polar transport on this same dilation quotient $K$, which
gives the same joint multiplicity counts after the sign change below
without identifying the limiting operators pointwise), whereas the
prime-built operators of \cite{primejacobi,paper1} are conditional on a
prime-sum estimate. Here one positive metric family $W_a=(M_a+\hpreg I)^{1/2}$
on the fixed space $K$ gives both the orthogonal layers $G_j$ and the
$\Sch_p$-limit $R_a\to R_\infty$ ($1<p<\infty$), with unbounded normal
generator $N=-3\I-R_\infty^{-1}=H-\I C$ on $\Ran R_\infty$, without polar
transport in the prescription and with fixed-width quadrature stability
(Theorem~\ref{th:grid}). Two explicit differences from \cite{vo} should be
noted when comparing the papers: first, \cite{vo} establishes a
quantitative $\Sch_2$ convergence rate along its dyadic path and an $\E^{-u}$
essential-norm wall for damped semigroups, whereas the present paper proves
no convergence rate as $a\downarrow0$ and no semigroup wall; second,
\cite{vo,overview} use the sign convention $N=H+\I C$ with joint spectrum
$(-\gamma,\beta-\tfrac12)$, whereas here $N=H-\I C$ acts by
$\gamma-\I(\beta-\tfrac12)$ (equal to $-\lambda$ in the strip coordinate
$\lambda=\I(\rho-\tfrac12)$ of Section~\ref{sec:strip}) and has joint
spectrum $(+\gamma,\beta-\tfrac12)$.

\subsection{Proof plan}
We first identify the quotient ideal $I_{a,b}$ and exclude singular inner
factors (Section~\ref{sec:strip}). A local family of orthonormal polynomials
then yields the fixed-input rate limits \eqref{eq:grades}
(Section~\ref{sec:rates}). For inputs varying with $a$, cancellation against
lower derivatives can strictly reduce the limiting energy; we determine the
exact residual projection via Mosco convergence and show that its directions
exhaust $K$, producing a limiting polar unitary $V:K\to\EE$
(Section~\ref{sec:variational}). Uniform multiplier convergence and an exact
positive-trace identity prevent spectral escape to zero and upgrade strong
convergence to $\Sch_p$ convergence ($1<p<\infty$) and trace-norm
convergence of $(1/4+Z^2)^{-1}$ (Section~\ref{sec:operators}). Finally, we
prove the fixed-width quadrature bound (Section~\ref{sec:grid}) and analyze
the remaining arithmetic obstruction and layer operators
(Section~\ref{sec:open} and Appendices~\ref{sec:loglayers}--\ref{sec:shift}).

\section{The Pulse and the Strip Quotient}
\label{sec:strip}

The following analysis derives the spectral divisor from the explicit pulse
$p(t)$; zero locations enter only after \eqref{eq:W} has been completely
specified.

\subsection{From sampled shifts to all shifts}
Set $g(u)=\E^{-\pi u^2}$. Direct differentiation gives
\[
 p(t)=(\partial_t^2-\tfrac14)
       \left(\E^{t/2}\sum_{\ell\ge1} g(\ell\E^t)\right).
\]
By Gaussian Poisson summation, the expression in parentheses at $t$ minus
its value at $-t$ equals $(\E^{-t/2}-\E^{t/2})/2$, which is annihilated by
$\partial_t^2-\tfrac14$; hence $p$ is even. For $t\ge0$ and $\ell\ge1$, we
have $u_\ell(t)\ge\pi>3/2$, so every summand in \eqref{eq:p} is strictly
positive, and by evenness $p(t)>0$ on all of $\R$. The series converges
locally normally on $|\im t|<\pi/4$. In every smaller closed substrip
$|\im t|\le\theta<\pi/4$, there exist $c,C_0>0$ such that
\begin{equation}
 |p(t)|\le C_0\exp(-c\,\E^{2|\re t|}) .                           \label{eq:decay}
\end{equation}
For $\re t\ge0$ this follows from $\re u_\ell(t)\ge(\pi\cos 2\theta)\ell^2\E^{2\re t}$
after absorbing polynomial factors; evenness gives $\re t<0$.

By local domination, the map $y\mapsto\E^{bt}p(\cdot-y)$ is holomorphic into
$A_a$ on $|\im y|<\pi/4$. Any continuous linear functional on $A_a$
annihilating the sample vectors in \eqref{eq:K} vanishes along $y=1/k\to 0$,
hence identically on $|\im y|<\pi/4$ by the identity theorem. Consequently,
$I_{a,b}$ equals the closed span of all real translates of $\E^{bt}p(t)$
(since translating the tilt only introduces a scalar factor), proving
translation invariance of $I_{a,b}$. By the weight ratio
$\cosh(2a(t+y))\le\E^{2a|y|}\cosh(2at)$, translations on $A_a$ have norm at
most $\E^{a|y|}$, and strong continuity follows by approximation with
compactly supported functions. The quotient $K=A_1/I_{1,0}$ inherits both
properties. The Laplace formula for the generator $-\I Z$ yields
$R=(Z-3\I)^{-1}=\I\int_0^\infty\E^{-3y}U_y\dd y$.

\subsection{The divisor and zero count}
Adopt the Fourier transform $\widehat f(z)=\int_\R f(t)\E^{-\I zt}\dd t$,
and put $P=\widehat p$. Estimate \eqref{eq:decay} ensures that $P$ is entire
and bounded on every closed horizontal strip of finite width. Putting
$s=\tfrac12-\I z$ and integrating by parts twice for $\re s>1$ (where
boundary terms vanish at both ends), absolute convergence of the Mellin sum
yields
\begin{equation}
 P(z)=s(s-1)\zeta(s)\int_0^\infty g(u)u^{s-1}\dd u
      =\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)=\xi(s).
                                                            \label{eq:xi}
\end{equation}
The identity persists to all $z\in\C$ by analytic continuation and matches
the convention of \cite[\S25.4]{dlmf}. Replacing $g$ by any even Schwartz
function $g_{\mathrm{in}}$ multiplies $P(z)$ by the entire factor
$(2\pi^{s/2}/\Gamma(s/2))\int_0^\infty g_{\mathrm{in}}(u)u^{s-1}\dd u$
(entire by even Taylor subtraction); Poisson summation after annihilating
the two elementary terms preserves rapid decay at the negative end, and as
shown in Proposition~\ref{le:ideal}, allowing all such lifts generates the
same ideal.

Strict positivity $p>0$ gives $P(\I\tau)>0$ for all $\tau\in\R$. The Euler
product and evenness exclude zeros in $\re s>1$ and $\re s<0$. Since $s=1$
corresponds to $z=\I/2$, \eqref{eq:xi} gives
$\lim_{s\to1}(s-1)\zeta(s)=2P(\I/2)>0$; thus the pole of $\zeta$ at $s=1$ is
simple (and $\xi(0)=\xi(1)>0$). For $\sigma>1$, the classical inequality
$3+4\cos u+\cos(2u)=2(1+\cos u)^2\ge0$ in the logarithm of the Euler product
gives $\zeta(\sigma)^3|\zeta(\sigma+\I t)|^4|\zeta(\sigma+2\I t)|\ge1$
\cite[\S3.3]{titchmarsh}, excluding zeros on $\re s=1$, and functional
symmetry excludes $\re s=0$. Hence the zeros of $P$ are precisely
\begin{equation}
 \lambda=\I(\rho-\tfrac12)=x+\I\delta,\quad
 x=-\gamma,\quad \delta=\beta-\tfrac12,\quad
 |\delta|<\tfrac12,\quad m_\lambda=m_\rho .                       \label{eq:labels}
\end{equation}
Throughout, sums over $\lambda$ run over distinct zeros unless multiplicities
are explicitly indicated. For $r\ge2$,
\[
 \max_{|z|\le r}|P(z)|\le 2C_0\int_0^\infty
        \exp(rt-c\E^{2t})\dd t \le C_0 c^{-r/2}\Gamma(r/2).
\]
Applying Jensen's formula \cite[Ch.~II]{garnett} on $|z|\le 2r$ with
$P(0)>0$ bounds the number of zeros in $|z|\le r$, counting orders, by
$O(r\log r)$ for $r\ge2$. Since $|\delta|<\tfrac12$, dyadic summation yields
\begin{equation}
  \sum_{|x|\le r}m_\lambda\ll r\log(2+r)\quad(r\ge1),\qquad
  \sum_\lambda m_\lambda(1+|x|)^{-q}<\infty\quad(q>1).
                                                              \label{eq:count}
\end{equation}

\subsection{Exclusion of singular inner factors}
The Fourier image $\HH_a$ of $A_a$ is a Hardy space on the strip
$|\im z|<a$; by Plancherel's theorem, the squared norm equals the sum of the
two squared $L^2$ boundary norms on $\im z=\pm a$ divided by $2\pi$. Set
$\kappa=\pi/(4a)$ and $\phi(z)=\tanh(\kappa z)$. Evaluating the beta
integral gives the reproducing kernel of $\HH_a$:
\[
 k_a(z,w)=\int_\R\frac{\E^{-\I(z-\bar w)t}}{w_a(t)}\dd t
   =\kappa\sech(\kappa(z-\bar w))
   =\frac{\sqrt{\phi'(z)}\,\overline{\sqrt{\phi'(w)}}}
                 {1-\phi(z)\overline{\phi(w)}} .
\]
Since reproducing kernels span densely, the map
$u\mapsto\sqrt{\phi'}\,u\circ\phi$ is unitary from the disk Hardy space
$H^2(\D)$ onto $\HH_a$.

\begin{lemma}[No singular inner factor]\label{le:end}
If $F\in\HH_a$ is nonzero, entire, and bounded on every closed horizontal
strip of finite width, then its disk representative $u\in H^2(\D)$ has no
singular inner factor.
\end{lemma}
\begin{proof}
Factor $u=S_\nu h$ with $h\in H^2(\D)$ and singular inner factor
$S_\nu(w)=\exp\!\big(-\int_{\partial\D}\frac{\zeta+w}{\zeta-w}\dd\nu(\zeta)\big)$,
where $\nu$ is a finite positive Borel measure on $\partial\D$ singular with
respect to normalized arclength $m$ \cite{beurling,garnett}. Away from
$\pm 1$, the representative $u$ extends analytically across $\partial\D$.
Write $P_r\nu(\theta)=\int_{\partial\D}\frac{1-r^2}{|\zeta-r\E^{\I\theta}|^2}\dd\nu(\zeta)$
for its Poisson integral. On any compact subarc of $\partial\D\setminus\{\pm 1\}$ free of zeros of
$u$, continuity yields $|u|\ge c>0$ near the arc, so $P_r\nu$ is bounded
above near the arc by $\log^+|h|+C\le |h|+C$. For every open set $G$ in the
interior of the chosen arc, Cauchy--Schwarz bounds $\int_G P_r\nu\dd m$ by
$C m(G)+\|h\|_{H^2}\sqrt{m(G)}$, uniformly for $r$ near $1$. Since
$(P_r\nu)m$ converges weak-$*$ to $\nu$, the Portmanteau open-set
inequality yields $\nu(G)\le C m(G)+\|h\|_{H^2}\sqrt{m(G)}$. Every
$m$-null subset of the arc interior lies in such open sets of arbitrarily
small length; hence $\nu$ is absolutely continuous there and, being
singular, vanishes there.

A countable collection of these interiors covers the zero-free part of
$\partial\D\setminus\{\pm 1\}$. Analytic continuation and the identity
theorem make the remaining boundary zeros of $u$ on
$\partial\D\setminus\{\pm 1\}$ isolated and therefore countable. The
restriction of the finite measure $\nu$ to this countable set (together with
$\{\pm1\}$) is a sum of atoms. An atom of mass $d>0$ at a finite boundary
zero forces radial decay bounded by
$C(1-r^2)^{-1/2}\exp(-d/(1-r))$ via point evaluation on $h$, contradicting
finite analytic order of $u$.

To treat the ends $\pm 1$, consider the shifted strip $0<\im z<2a$. The
conformal map $z\mapsto\phi(z-\I a)$ carries its lower edge $\R$ onto the
lower semicircle of $\partial\D$. Transferring $F$ to $\D$ by pure
composition produces a nonzero bounded analytic function on $\D$. Dividing
out a finite zero at the disk center if necessary, Jensen's formula and
Fatou's lemma yield an integrable negative boundary logarithm. Along the
lower edge, the angular density is
$|\phi'(x-\I a)|=2\kappa\sech(2\kappa x)$, so in particular
\[
    \int_\R \log^-|F(x)|\,\E^{-2\kappa|x|}\dd x<\infty ,
    \qquad \log^- t=\max(0,-\log t).
\]
Returning to the original strip $|\im z|<a$, an atom of mass $d>0$ at $+1$
implies for all $x\in\R$ that
\[
 |F(x)|\le\frac{\sqrt{\phi'(x)}\,\|h\|_{H^2}}{\sqrt{1-\phi(x)^2}}
       \exp\!\left(-d\frac{1+\phi(x)}{1-\phi(x)}\right)
    =\sqrt\kappa\,\|h\|_{H^2}\exp(-d\,\E^{2\kappa x}),
\]
which contradicts the integrability of $\log^-|F(x)|\,\E^{-2\kappa|x|}$ at
$+\infty$. An atom at $-1$ gives the identical contradiction at $-\infty$.
\end{proof}

\begin{proposition}[Strip ideal]\label{le:ideal}
The Fourier image of $I_{a,b}$ is $B_{a,b}\HH_a$, where $B_{a,b}$ is the
Blaschke product for the interior zeros $\lambda-\I b$ with $|\delta-b|<a$,
counted with orders. No zero on either boundary line $|\delta-b|=a$
contributes. The functions
\begin{equation}
  t^\ell\E^{\I xt+(\delta-b)t}/w_a(t),\qquad
        |\delta-b|<a,\quad 0\le\ell<m_\lambda                      \label{eq:jets}
\end{equation}
span $I_{a,b}^{\perp}$ after closure.
\end{proposition}
\begin{proof}
We first verify that the Fourier image of $I_{a,b}$ is invariant under
multiplication by $\phi(z)=\tanh(\kappa z)$ (the disk shift). Because the
poles of $\phi$ lie at $\pm 2\I a,\pm 6\I a,\dots$, shifting the inverse
Fourier contour of $\phi(z)\E^{-\epsilon z^2}$ to horizontal lines at height
strictly between $a$ and $2a$ shows that its inverse Fourier transform is
integrable against $\E^{a|t|}$. Convolution therefore preserves $I_{a,b}$ by
the translation norm bound. As $\epsilon\downarrow 0$, multiplication by
$\phi(z)\E^{-\epsilon z^2}$ converges strongly to multiplication by $\phi(z)$
by dominated convergence on the two boundary lines $\im z=\pm a$.
Beurling's invariant-subspace theorem \cite{beurling,nikolski} thus identifies the
Fourier image of $I_{a,b}$ with an inner multiple of $\HH_a$. Its inner
function divides the inner factor of $P(z+\I b)$, which has no singular
factor by Lemma~\ref{le:end} and no Blaschke factor from boundary zeros.
Conversely, every translate of $\E^{bt}p(t)$ is divisible by $B_{a,b}$,
giving equality. (Every even Schwartz lift mentioned after \eqref{eq:xi}
decays super-polynomially in $t$ and has Fourier transform divisible by
$B_{a,b}$, while the collection of all such lifts includes the Gaussian $g$
and its dilates, so their tilted closed span equals $I_{a,b}$.) Finally,
under the first-variable-linear inner product on $A_a$, the vectors
\eqref{eq:jets} represent the derivative evaluations
$f\mapsto\I^\ell\widehat f^{(\ell)}(\lambda-\I b)$ literally (with scalar
factor~$1$), so their common annihilator is precisely $B_{a,b}\HH_a$.
\end{proof}

\section{The Distance at Every Order}
\label{sec:rates}

Write $\widehat v_0\in\HH_1$ for the Fourier transform of the minimum-norm
representative of $v\in K$. Lifting $Rv$ by the one-sided convolution gives
the Fourier transform and derivative readings
\[
  L_v(z)=\frac{\widehat v_0(z)}{z-3\I},\qquad
  d_{\lambda,\ell}v=\I^\ell L_v^{(\ell)}(\lambda)
                       \quad (0\le\ell<m_\lambda),
\]
which do not depend on the choice of representative of $v$. Applying
Cauchy--Schwarz against $w_1$ gives, for each fixed $\ell\ge0$,
\begin{equation}
 |L_v^{(\ell)}(z)|\le C_\ell\|v\|/(1+|\re z|)
                    \qquad (|\im z|\le 7/8).
                                                               \label{eq:ev}
\end{equation}
Introduce the closed comparison subspaces
\[
 \mathcal F_j=\{v\in K:d_{\lambda,\ell}v=0
              \text{ whenever }0\le\ell<\min(j,m_\lambda)\},
\]
defined equivalently by the vanishing of the corresponding derivatives of
$\widehat v_0$. Define the measured map $T_a:K\to\LL_a:=L^2(D,\mu_a;A_a)$ by
\[
 (T_av)(b)=a^{-1}\Pi_{a,b}(\E^{bt}f),\qquad
 \Pi_{a,b}=\proj_{I_{a,b}^{\perp}},\qquad \|T_av\|^2=M_a(v).
\]

\subsection{Orthonormal polynomial coordinates and the sampling lemma}
For $-1<s<1$, let $p_{s,k}$ be the real orthonormal polynomial of degree $k$
with positive leading coefficient for the weight $\E^{2sr}\dd r/(2\cosh(2r))$.
For $m\ge1$ and $0\le\ell<m$, define the coefficient vector and integrated
squared norm
\begin{equation}
 c_{m,\ell}(s)=\big([r^\ell]p_{s,k}\big)_{0\le k<m},\qquad
 C_{m,\ell}=\scaleint\|c_{m,\ell}(s)\|^2\dd s,                \label{eq:c}
\end{equation}
where $[r^\ell]$ extracts the coefficient of $r^\ell$. For each interior
$s\in(-1,1)$, the columns $(c_{m,\ell}(s))_{0\le\ell<m}$ are linearly
independent by triangularity. For fixed $m$, they are continuous on $(-1,1)$
by Gram--Schmidt and uniformly bounded there: since
$\E^{2sr}/(2\cosh(2r))\ge\E^{-2}/(2\cosh 2)$ on $[-1,1]\times(-1,1)$, the
weighted norm dominates a fixed positive multiple of the $L^2([-1,1])$ norm,
which controls all coefficients in fixed degree. In particular,
$0<C_{m,\ell}<\infty$.

For each displacement $\delta$ in \eqref{eq:labels}, define a measure
$\nu_{a,\delta}$ on $(-1,1)$ by restricting $a^{-1}\mu_a$ to
$\{b\in D:|\delta-b|<a\}$ and pushing forward via $b\mapsto s=(\delta-b)/a$.
Because $|\delta|<1/2$ and $a<1/8$, the interval $(\delta-a,\delta+a)$ lies
strictly inside $D=[-3/4,3/4]$.

\begin{lemma}[Moving samples]\label{le:samples}
The measures $\nu_{a,\delta}$ have uniformly bounded total mass for small
$a$. If $(g_a)$ are uniformly bounded on $(-1,1)$ and converge uniformly on
compact subintervals of $(-1,1)$ to a continuous function $g$, then
\[
        \int_{(-1,1)} g_a\dd\nu_{a,\delta}\ \longrightarrow\ \scaleint g(s)\dd s .
\]
\end{lemma}
\begin{proof}
For Lebesgue measure, the claim is dominated convergence. For a tagged
partition \eqref{eq:mesh}, the $\nu_{a,\delta}$-mass of any subinterval of
$(-1,1)$ of length $l$ differs from $l$ by at most $4h_a/a$, since only
partition cells meeting the two endpoints can affect membership differently
from their tags (including tags landing exactly on strip edges, even with
repeated endpoint tags). Approximating $g$ by step functions on a compact
interior subinterval and removing two arbitrarily short end intervals
completes the proof.
\end{proof}

\begin{proposition}[Fixed-input rate formula]\label{le:rate}
For every $v\in\mathcal F_j$,
\begin{equation}
 \lim_{a\downarrow0}a^{-2j}\|T_av\|^2
      =\sum_{m_\lambda>j} C_{m_\lambda,j}|d_{\lambda,j}v|^2
      =\sum_{m_\lambda>j} C_{m_\lambda,j}
                      \frac{|\widehat v_0^{(j)}(\lambda)|^2}{|\lambda-3\I|^2}.
                                                              \label{eq:rate}
\end{equation}
The resulting quadratic form is bounded on $\mathcal F_j$.
\end{proposition}
\begin{proof}
In $\HH_a$, set $K_B=\HH_a\ominus B\HH_a$ for any inner function $B$. Inner
isometry gives $K_{B_1B_2}=K_{B_1}\oplus B_1 K_{B_2}$, extending to ordered
infinite Blaschke products because divisibility by every finite prefix
implies divisibility by the full product. Fix once and for all a single
global enumeration of all distinct zeros $\lambda$ of $P$, independent of
$b$, keeping all $m_\lambda$ copies of each point together. At any $b\in D$,
place the Blaschke product of all active interior blocks with
$m_\lambda\le j$ first. Since $v\in\mathcal F_j$, the tilted function
$L_v(\cdot+\I b)$ is divisible by this product and has zero projection onto
the first summand.

For each remaining active interior point $\lambda$ ($|\delta-b|<a$,
$m_\lambda>j$), write $\theta_\lambda$ for the elementary inner factor at
$\lambda-\I b$, $e_\lambda$ for the normalized reproducing kernel at
$\lambda-\I b$, and $B_{<\lambda}$ for the prefix Blaschke product over all
active points with $m_\mu\le j$ together with all active points preceding
$\lambda$ in the fixed global enumeration. An orthonormal basis of the
remaining model space is given by the Takenaka--Malmquist system
\cite{nikolski}
\[
       \psi_{\lambda,k}=B_{<\lambda}\theta_\lambda^k e_\lambda,
                     \qquad 0\le k<m_\lambda .
\]
Indeed, $K_{\theta_\lambda}=\C e_\lambda$ because vanishing at $\lambda-\I b$
is equivalent to divisibility by $\theta_\lambda$; iterating the orthogonal
splitting generates these vectors for every finite prefix, and any vector
in the remaining model space orthogonal to all of them is divisible by the
removed $m_\mu\le j$ product and by every successive prefix, hence lies in
$B_{a,b}\HH_a$ and vanishes. To verify Borel measurability in $b$, realize
each factor by the explicit origin-oriented formula \eqref{eq:factor} of
Section~\ref{sec:grid} (which equals $1$ whenever a zero is inactive,
$|\delta_\mu-b|\ge a$) and extend inactive basis vectors by $0$. At each
interior argument $z$, the prefix products are pointwise limits of
measurable finite products and $e_\lambda(z)$ varies continuously while
active; evaluations on a countable dense subset of the strip determine the
coordinates against a total family of reproducing kernels, whose
Gram--Schmidt orthonormalization gives strong measurability by
finite-dimensional projection. Scalar phases drop out of squared
coefficients.

\step{Uniform majorant}
For each remaining interior point $\lambda=x+\I\delta$ ($|\delta-b|<a$),
write $z=u\pm\I a$ on the two boundary lines and set $t=|u-x|$. Since
$|\im(z+\I b)|<7/8$, Taylor expansion at $\lambda$ using the $j$ vanishing
derivatives together with \eqref{eq:ev} gives for $t\le 1$, and directly
from \eqref{eq:ev} via $1+|x|\le(1+|u|)(1+t)$ for $t>1$,
\[
 |L_v(z+\I b)|\le C_j\|v\|(t+2a)^j(1+t)/(1+|x|).
\]
Inner multipliers have unit boundary modulus. Because the diagonal of $k_a$
satisfies $k_a(\lambda-\I b,\lambda-\I b)=\kappa\sec(\tfrac\pi2(\delta-b)/a)\ge\pi/(4a)$,
the normalized kernel has unit boundary norm and obeys
\[
 |e_\lambda(u\pm\I a)|\le C a^{-1/2}\E^{-\pi t/(4a)}\qquad(t>a).
\]
Applying Cauchy--Schwarz on $t\le a$ (total line length $4a$) and
integrating the exponential tail on $t>a$ yields
\begin{equation}
 |\ip{L_v(\cdot+\I b)}{\psi_{\lambda,k}}|
        \le C_j a^{j+1/2}\|v\|/(1+|x|) .                         \label{eq:major}
\end{equation}
Crucially, $C_j$ is independent of $k$, $m_\lambda$, zero spacing, and
proximity to the strip edges.

\step{Prefix omission at a fixed point}
Fix $\lambda=x+\I\delta$ and $k<m_\lambda$, and put $b=\delta-as$. In the
centered disk chart $\tanh(\pi(z-x)/(4a))$, normalize all other factors in
$B_{<\lambda}$ to be positive at the chart origin. By local finiteness of
zeros of $P$, points with the same horizontal coordinate $x$ and a different
displacement $\delta'\ne\delta$ exit the strip for all sufficiently small
$a$, uniformly in $s\in(-1,1)$, while all other points satisfy
$\inf_{x'\ne x}|x'-x|>0$. Their disk images $\alpha$ approach $\pm 1$ with
radial defect $1-|\alpha|\le 4\exp(-\pi|x'-x|/(2a))$, whose sum with orders
tends to zero by \eqref{eq:count}. On the boundary segments
$z=x+a(u\pm\I)$ with $|u|\le L$ fixed, the disk images $w$ stay bounded away
from $\pm 1$. Each origin-positive factor
$(|\alpha|-(\bar\alpha/|\alpha|)w)/(1-\bar\alpha w)$ differs from $1$ by
$(1-|\alpha|)(1+(\bar\alpha/|\alpha|)w)/(1-\bar\alpha w)=O_L(1-|\alpha|)$
uniformly on $|u|\le L$. Thus the prefix product tends uniformly to $1$ on
those segments. By the same bound as \eqref{eq:major}, the cost of omitting
$B_{<\lambda}$ on $|u|>L$ ($L>1$), after dividing by $a^{j+1/2}$, is at most
\[
  C_j\|v\|\int_L^\infty (2+r)^{j+1}\E^{-\pi r/4}\dd r.
\]
Hence removing $B_{<\lambda}$ changes the inner product up to phase by
$o(a^{j+1/2})$, uniformly on compact subintervals of $s\in(-1,1)$.

\step{Single-coefficient limit}
By Proposition~\ref{le:ideal}, the orthonormal tuple
$(\theta_\lambda^\ell e_\lambda)_{0\le\ell\le k}$ spans the same subspace
as the first $k+1$ derivative representatives \eqref{eq:jets} at
$\lambda-\I b$, so its last vector $\theta_\lambda^k e_\lambda$ coincides
up to a unit phase with the $k$-th Gram--Schmidt vector of \eqref{eq:jets},
which has the explicit physical representation
\begin{equation}
 e_{a,\lambda,s,k}(t)=
  \sqrt a\,\frac{\E^{\I xt+sat}p_{s,k}(at)}{w_a(t)},              \label{eq:local}
\end{equation}
of unit norm in $A_a$ by substituting $r=at$. Pairing $\E^{b\cdot}f$
linearly in the first variable against \eqref{eq:local} and using
$b+as=\delta$ together with $\I^\ell(-\I)^\ell=1$ gives the exact identity
\begin{equation}
 \ip{\E^{b\,\cdot}f}{e_{a,\lambda,s,k}}
     =\sqrt a\sum_{\ell=0}^k a^\ell [r^\ell]p_{s,k}\ d_{\lambda,\ell}v,
                                                               \label{eq:reading}
\end{equation}
with no extra factorial or $2\pi$ factor. For $v\in\mathcal F_j$, dividing
$|\ip{L_v(\cdot+\I b)}{\psi_{\lambda,k}}|^2$ by $a^{2j+1}$ therefore
converges locally uniformly in $s\in(-1,1)$ to
$|[r^j]p_{s,k}|^2|d_{\lambda,j}v|^2$.

Finally, Parseval's identity (with Tonelli's theorem justified by the
global strong measurability established above) and the substitution
$a^{-1}\dd\mu_a=\dd\nu_{a,\delta}$ multiply the squared coefficients by
exactly $a^{-2j-1}$. Applying Lemma~\ref{le:samples} at each $(\lambda,k)$
and summing with the summable majorant $C_j\|v\|^2/(1+|x|)^2$ per
$(\lambda,k)$ (giving $m_\lambda C_j\|v\|^2/(1+|x|)^2$ per distinct zero
$\lambda$) from \eqref{eq:major} and \eqref{eq:count} establishes both
convergence and boundedness in \eqref{eq:rate}. The last equality follows
from the product rule because lower derivatives of $\widehat v_0$ vanish at
$\lambda$.
\end{proof}

\subsection{Identification of the layers and explicit low-order constants}
Equation \eqref{eq:rate} and $C_{m,j}>0$ yield $F_j=\mathcal F_j$ by
induction on $j$. Since $\bigcap_{j\ge0}F_j=\{0\}$ by
Proposition~\ref{le:ideal} at width $1$, every nonzero $v\in K$ has a unique
first index $j$ with $v\in F_j\setminus F_{j+1}$ and
$M_a(v)\sim a^{2j}q_j(v)$, establishing the rate description and orthogonal
decomposition in Theorem~\ref{th:rank}. Multiplication by $\E^{-\I yz}$ or
$(z-3\I)^{-1}$ preserves the vanishing orders defining $\mathcal F_j$.

Moreover, arbitrary readings on finitely many derivative coordinates, with
zero on all infinitely many remaining coordinates, are realized in $K$ at
width $1$: for a chosen zero $\lambda$, let $\theta_{\lambda,1}$ denote the
width-$1$ elementary Blaschke factor at $\lambda$, take the full width-$1$
Blaschke product $B_{1,0}$ with $\theta_{\lambda,1}^{m_\lambda}$ removed,
and multiply by the reproducing kernel $k_1(\cdot,\lambda)$ (nonzero at
$\lambda$) and a polynomial of degree $<m_\lambda$ in $\theta_{\lambda,1}$. The
resulting evaluation matrix at $\lambda$ is triangular with nonzero diagonal
(including the factor $(z-3\I)^{-1}$ in $L_v$), while all other zeros are
annihilated identically. Summing over a finite set of labels solves the
finite interpolation problem (with no uniform norm bound required as the
finite set grows).

To record the first two orders explicitly, set $\alpha=\pi s/2$. The weight
$\E^{2sr}\dd r/(2\cosh(2r))$ has total mass $\pi/(4\cos\alpha)$, mean
$(\pi/4)\tan\alpha$, and variance $(\pi^2/16)\sec^2\alpha$ (obtained by
logarithmic differentiation). Substituting the resulting degree-$0$ and
degree-$1$ orthonormal polynomials into \eqref{eq:c} gives
\[
 C_{1,0}=\frac{16}{\pi^2},\qquad
 C_{2,0}=\frac{16}{\pi^2}\!\left(1+\frac13\right),\qquad
 C_{2,1}=\frac{512}{3\pi^4}.
\]
Thus a double zero increases the leading scalar weight by a factor of $4/3$,
while the second orthogonal eigenvector appears at order $a^2$ on
$F_1=\ker q_0$.

\section{The Metric for Moving Inputs}
\label{sec:variational}

Proposition~\ref{le:rate} governs fixed inputs $v\in F_j$. In
\eqref{eq:W}, however, the operator $W_a^{-1}$ produces inputs varying with
$a$, for which small lower derivatives can cancel against the leading order.
We compute the resulting residual projection and construct the limiting
polar unitary on $K$.

\subsection{Comparison across changing range spaces}
Writing $m=m_\lambda$ and $c_{\lambda,\ell}=c_{m,\ell}$, define the
comparison Hilbert space
\[
 \EE_\lambda=\Span\{c_{\lambda,0},\ldots,c_{\lambda,m-1}\}
        \subset L^2((-1,1),\dd s;\C^m),\qquad
 \EE=\bigoplus_\lambda\EE_\lambda.
\]
Each finite-dimensional block $\EE_\lambda$ consists of continuous functions
on $(-1,1)$, so pointwise evaluation at discrete tags is canonical. Set
\[
 X_av=(T_av,\sqrt{\hpreg}\,v)\in\LL_a\oplus K,\qquad
 V_a=X_aW_a^{-1}.
\]
Because $X_a^*X_a=M_a+\hpreg I=W_a^2$, the map $V_a:K\to\LL_a\oplus K$ is an
isometry. For $w\in\EE_\lambda$, define the local embedding
$B_\lambda^{(a)}w\in\LL_a\oplus K$ to have second component zero and first
component
\begin{equation}
   (B_\lambda^{(a)}w)(b,t)=
      a^{-1/2}\sum_{k<m} w_k(s)e_{a,\lambda,s,k}(t),
       \qquad s=(\delta-b)/a,\quad |s|<1,                         \label{eq:B}
\end{equation}
and zero for $|s|\ge1$. Put $D_\lambda^{(a)}=(B_\lambda^{(a)})^*B_\lambda^{(a)}$.

\begin{lemma}[Local Gram matrices and exact readings]\label{le:gram}
For each fixed pair of labels $\lambda,\mu$,
\begin{equation}
  (B_\lambda^{(a)})^*B_\mu^{(a)}\longrightarrow
  \begin{cases}I&\lambda=\mu,\\0&\lambda\ne\mu\end{cases}
        \quad\text{in norm as }a\downarrow 0.                  \label{eq:gram}
\end{equation}
Moreover, for every $v\in K$ and every integer $j\ge0$,
\begin{equation}
 (B_\lambda^{(a)})^*a^{-j}X_av
    =D_\lambda^{(a)}\sum_{\ell<m_\lambda}
                  a^{\ell-j}c_{\lambda,\ell}\,d_{\lambda,\ell}v .
                                                               \label{eq:exact}
\end{equation}
\end{lemma}
\begin{proof}
For $\lambda=\mu$, orthonormality of $(e_{a,\lambda,s,k})_{k<m}$ in $A_a$
reduces the pairing to $\int_{-1}^{1}\ip{w(s)}{u(s)}\dd\nu_{a,\delta}$,
which converges to $\ip{w}{u}_{\EE_\lambda}$ by Lemma~\ref{le:samples}. For
$\lambda\ne\mu$, distinct displacements have disjoint strip supports for
small $a$; for equal displacements and distinct frequencies $x\ne x'$, the
cross terms reduce to the Fourier integral of a polynomial times
$\E^{2sr}/(2\cosh(2r))$ evaluated at frequency $(x'-x)/a$. On compact
subintervals of $(-1,1)$ these integrands form a compact family in
$L^1(\R)$ by continuous dependence and exponential domination, so the
Riemann--Lebesgue lemma applies uniformly by finite approximation. On all of
$(-1,1)$, Cauchy--Schwarz and uniform boundedness of $c_{\lambda,\ell}$
yield a uniform bound, so Lemma~\ref{le:samples} gives convergence to $0$.
Finite dimension upgrades entrywise convergence to operator norm.

Finally, because each $e_{a,\lambda,s,k}$ lies in $I_{a,b}^{\perp}$, the
projection $\Pi_{a,b}$ drops out identically when pairing $a^{-j}X_av$ with
\eqref{eq:B}, and \eqref{eq:reading} yields \eqref{eq:exact} exactly (for
both continuous and tagged atomic measures $\mu_a$).
\end{proof}

For $z_a\in\LL_a\oplus K$ and $z\in\EE$, write $z_a\leadsto z$ if
\begin{equation}
 \lim_{S\uparrow}\limsup_{a\downarrow0}
     \left\|z_a-\sum_{\lambda\in S} B_\lambda^{(a)}z_\lambda\right\|=0 ,
                                                              \label{eq:lead}
\end{equation}
where $S$ increases through finite sets of labels. Equivalently,
$\|z_a\|\to\|z\|$ and $(B_\lambda^{(a)})^*z_a\to z_\lambda$ for each fixed
$\lambda$: sufficiency follows by expanding the square in \eqref{eq:lead} via
\eqref{eq:gram}, and necessity follows by testing against finite sums
(using the uniform norm bound on each fixed $B_\lambda^{(a)}$ implied by
$(B_\lambda^{(a)})^*B_\lambda^{(a)}\to I$ in \eqref{eq:gram}). The
relation is independent of the exhaustion, respects finite linear
combinations and norm approximation, and for any bounded family $(z_a)$ with
local limits $z_\lambda$ satisfies
\begin{equation}
        \sum_\lambda\|z_\lambda\|^2\le\liminf_{a\downarrow0}\|z_a\|^2
                                                              \label{eq:liminf}
\end{equation}
by testing against finite sums and applying Cauchy--Schwarz (and likewise
along subsequences).

For fixed $v\in F_j$, Proposition~\ref{le:rate}, \eqref{eq:exact}, and
$a^{-2j}\hpreg\|v\|^2\to0$ imply
\begin{equation}
       a^{-j}X_av\leadsto A_j^{\mathrm{loc}}v,\qquad
       (A_j^{\mathrm{loc}}v)_\lambda=c_{\lambda,j}\,d_{\lambda,j}v
                   \quad(m_\lambda>j),                          \label{eq:fixed}
\end{equation}
with zero component when $m_\lambda\le j$; the map
$A_j^{\mathrm{loc}}:F_j\to\EE$ is bounded.

\subsection{Residuals and Mosco convergence}
In the spirit of Mosco convergence of quadratic forms \cite{mosco}, we
determine the exact variational limit of $Q_{a,j}$ along weakly convergent
families. For $j<m_\lambda$, define the Gram--Schmidt residual in
$\EE_\lambda$ by
\begin{align}
 r_{\lambda,j}&=c_{\lambda,j}-
       \proj_{\Span\{c_{\lambda,\ell}:\ell<j\}}c_{\lambda,j},
                                                            \label{eq:res}\\
 (J_jv)_\lambda&=r_{\lambda,j}\,d_{\lambda,j}v,\qquad
 \RR_j=\bigoplus_{m_\lambda>j}\C r_{\lambda,j} ,             \notag
\end{align}
with zero component for $m_\lambda\le j$. (The projection uses the
integrated inner product on $\EE_\lambda$, because a lower derivative
contributes a single scalar coefficient across all $s\in(-1,1)$.)
Triangularity ensures $r_{\lambda,j}\ne0$. By \eqref{eq:fixed} and finite
interpolation, $J_j:F_j\to\RR_j$ is bounded with kernel $F_{j+1}$ and dense
range in $\RR_j$. Put $S_j=J_j^*J_j$ on $F_j$; then $S_j^{1/2}$ has dense
range in $G_j=F_j\ominus F_{j+1}$, and its polar factorization gives a
unitary $V_j:G_j\to\RR_j$ satisfying $J_j=V_j S_j^{1/2}$ on $F_j$.

\begin{proposition}[Lower bound and recovery]\label{le:mosco}
Fix $j\ge0$ and set $Q_{a,j}(v)=\|a^{-j}X_av\|^2$. If $v_a\rightharpoonup v$
weakly in $K$ and $\liminf Q_{a,j}(v_a)<\infty$, then $v\in F_j$ and
\[
       \liminf_{a\downarrow0} Q_{a,j}(v_a)\ge\|J_jv\|^2 .
\]
If $Q_{a,j}(v_a)\to\|J_jv\|^2$, then $a^{-j}X_av_a\leadsto J_jv$.
Conversely, every $v\in F_j$ admits a family $v_a\to v$ in norm such that
$Q_{a,j}(v_a)\to\|J_jv\|^2$.
\end{proposition}
\begin{proof}
Pass to a subsequence attaining the finite lower limit. For each fixed
$\lambda$, $D_\lambda^{(a)}$ has uniformly bounded inverse eventually by
\eqref{eq:gram}, so \eqref{eq:exact} and linear independence of the columns
$c_{\lambda,\ell}$ bound every scaled coefficient
$a^{\ell-j}d_{\lambda,\ell}v_a$. For $\ell<\min(j,m_\lambda)$, the unscaled
readings $d_{\lambda,\ell}v_a$ tend to zero; weak continuity gives
$v\in F_j$. For $\ell>j$, boundedness of $(v_a)$ forces
$a^{\ell-j}d_{\lambda,\ell}v_a\to0$, while at $\ell=j$ weak continuity gives
$d_{\lambda,j}v_a\to d_{\lambda,j}v$.

Extracting a diagonal subsequence over the countably many labels makes all
lower scaled coefficients converge. Each limiting local vector $z_\lambda$
differs from $(J_j v)_\lambda$ by a vector in
$\Span\{c_{\lambda,\ell}:\ell<\min(j,m_\lambda)\}$, which is orthogonal to
$r_{\lambda,j}$. Hence \eqref{eq:liminf} yields
\[
 \liminf Q_{a,j}(v_a)\ge
        \sum_\lambda\|z_\lambda\|^2
      =\|J_jv\|^2+\sum_\lambda\|z_\lambda-(J_jv)_\lambda\|^2 .
\]
When $Q_{a,j}(v_a)\to\|J_jv\|^2$, every subsequence has a further
subsequence along which $z_\lambda=(J_jv)_\lambda$ for all $\lambda$; the
criterion for \eqref{eq:lead} then gives $a^{-j}X_av_a\leadsto J_jv$ on the
full family and rules out any norm defect.

For recovery, fix a finite set of labels $S_k$. At each $\lambda\in S_k$
with $m_\lambda>j$, prescribe the coefficients of the negative projection of
$(A_j^{\mathrm{loc}}v)_\lambda$ onto $\Span\{c_{\lambda,\ell}:\ell<j\}$;
prescribe zero at all labels outside $S_k$. For each $\ell<j$, width-$1$
finite interpolation (Section~\ref{sec:rates}) produces $w_\ell\in F_\ell$
carrying these $\ell$-th readings with all other derivative orders set to
zero. Putting $v_a=v+\sum_{\ell<j}a^{j-\ell}w_\ell$ gives $v_a\to v$ in norm
and, by \eqref{eq:fixed},
$a^{-j}X_av_a\leadsto A_j^{\mathrm{loc}}v+\sum_{\ell<j}A_\ell^{\mathrm{loc}}w_\ell$.
As $S_k$ exhausts all labels, the limiting vectors
$z^{(k)}:=A_j^{\mathrm{loc}}v+\sum_{\ell<j}A_\ell^{\mathrm{loc}}w_\ell^{(k)}$
converge in $\EE$ to $J_jv$ because orthogonal projections are contractions
and the tail of $A_j^{\mathrm{loc}}v$ vanishes. Passing to a subsequence of
$(S_k)$ so that $|\|z^{(k)}\|^2-\|J_jv\|^2|<1/(2k)$ for every $k\ge1$, and
then choosing strictly decreasing width thresholds $a_k\downarrow0$ so that
for all $0<a\le a_k$ both $\|\sum_{\ell<j}a^{j-\ell}w_\ell^{(k)}\|<1/k$ and
$|Q_{a,j}(v_a^{(k)})-\|z^{(k)}\|^2|<1/(2k)$, setting $v_a:=v_a^{(k)}$ on
$(a_{k+1},a_k]$ yields recovery without any uniform interpolation estimate.
\end{proof}

\subsection{Passage to a limiting polar unitary on \texorpdfstring{$K$}{K}}
For $u\in K$, set
\[
 D_{a,j}=(I+a^{-2j}W_a^2)^{-1},\qquad
 D_j=(I_{F_j}+S_j)^{-1}\proj_{F_j}.
\]
The vector $v_a=D_{a,j}u$ uniquely minimizes $\|v-u\|^2+Q_{a,j}(v)$ on $K$,
while $v=D_ju$ uniquely minimizes $\|v-u\|^2+\|J_jv\|^2$ on $F_j$. Testing
$v=0$ bounds both $(v_a)$ and $Q_{a,j}(v_a)$. By Proposition~\ref{le:mosco},
every weak cluster point of $(v_a)$ lies in $F_j$; weak lower
semicontinuity together with the recovery sequence at $v$ forces $v_a$ to
converge weakly to $v$ and both nonnegative terms to converge separately to
their limiting values. Consequently $v_a\to v$ strongly in $K$ and
$a^{-j}X_av_a\leadsto J_jv$.

Because $W_a$ commutes with $D_{a,j}$ and $0\le D_{a,j}\le I$, continuous
functional calculus on $[0,1]$ via polynomial approximation gives
\[
 y_a=a^{-j}W_aD_{a,j}u
      =\sqrt{D_{a,j}(I-D_{a,j})}\,u
       \longrightarrow \sqrt{D_j(I-D_j)}\,u=S_j^{1/2}D_j u=:y.
\]
Since $D_j(K)=F_j$ and $\overline{\Ran S_j^{1/2}}=G_j$, the vectors $y$ are
dense in $G_j$. Moreover $V_a y_a=a^{-j}X_av_a\leadsto V_j y$. Since $V_a$
is isometric, we may replace $y_a$ by $y$ and extend by density to all of
$G_j$. Taking finite sums across layers and using density yields
\begin{equation}
       V_a z\leadsto V z\quad(z\in K),\qquad
             V=\bigoplus_{j\ge0} V_j:K\longrightarrow\EE .
                                                              \label{eq:polar}
\end{equation}
Because $(r_{\lambda,j})_{0\le j<m_\lambda}$ is an orthogonal basis of
$\EE_\lambda$ for every $\lambda$, the operator $V:K\to\EE$ is unitary and
independent of the allowed sampling $\mu_a$ and regularizer $\hpreg$.

\section{From the Metric to the Operator Limit}
\label{sec:operators}

\subsection{Bounded analytic multipliers}
For any bounded analytic function $F$ on $|\im z|<1$, let $Y(F)$ be its
Fourier multiplier on $K$, satisfying $\|Y(F)\|\le\|F\|_\infty$ via the disk
model. Define $\mathcal Y_a(F)$ on $\LL_a\oplus K$ to act on each fiber of
$\LL_a$ as the compression of multiplication by $F(\cdot+\I b)$ to
$I_{a,b}^{\perp}$ (zero on $I_{a,b}$), and on the second summand $K$ as
$Y(F)$. Measurability follows from the measurable projections and boundary
multiplications, and $\|\mathcal Y_a(F)\|\le\|F\|_\infty$.

Since tilting $f$ by $\E^{bt}$ shifts its Fourier argument by $+\I b$ and
$I_{a,b}$ is invariant under multiplication by $F(\cdot+\I b)$, commuting
$Y(F)$ with $R$ gives
\begin{equation}
 X_aY(F)=\mathcal Y_a(F)X_a,\qquad
 W_aY(F)W_a^{-1}=V_a^*\mathcal Y_a(F)V_a .                    \label{eq:intert}
\end{equation}
The second identity follows from $X_a=V_a W_a$ and $V_a^*V_a=I$; taking its
adjoint requires no assumption that $\Ran V_a$ reduces $\mathcal Y_a(F)$.

Let $\Delta(F)$ act on each block $\EE_\lambda$ as scalar multiplication by
$F(\lambda)$. We claim that for every fixed $z\in K$,
\begin{equation}
  \sup_{\|F\|_\infty\le1}
 \|(W_aY(F)W_a^{-1}-V^*\Delta(F)V)z\|\longrightarrow0             \label{eq:uniform}
\end{equation}
and the same holds for adjoints. Indeed, on the two boundary lines
$w=u\pm\I a$ of a fiber with $b=\delta-as$, Cauchy's estimate on
$|\im z|\le 7/8$ gives $|F(w+\I b)-F(\lambda)|\le 8(|u-x|+2a)$ for all
$\|F\|_\infty\le 1$. In Fourier coordinates, the transform of \eqref{eq:local} is a unit phase
times $\theta_\lambda^k e_\lambda$, and $|\theta_\lambda|=1$ a.e.\ on
$\im z=\pm a$, so its boundary modulus equals $|e_\lambda|$ independently
of $k$; its squared modulus has second moment about $x$ at most $Ca^2$ by
unit mass on $|u-x|\le a$ and the exponential tail from
Section~\ref{sec:rates}.
Multiplying \eqref{eq:local} by $F(w+\I b)-F(\lambda)$ therefore costs at
most $Ca$ in norm. For the adjoint, compressing multiplication by
$\overline{F(w+\I b)}-\overline{F(\lambda)}$ in the boundary Hilbert space
has the same norm bound. By \eqref{eq:B} and Lemma~\ref{le:samples}, for
every fixed $w_0\in\EE_\lambda$,
\[
 \sup_{\|F\|_\infty\le1}
 \|(\mathcal Y_a(F)-F(\lambda)I) B_\lambda^{(a)}w_0\|=O_{\lambda,w_0}(a),
\]
and likewise for adjoints. If $Vz$ is supported at a single label $\lambda$,
then $\|V_a z-B_\lambda^{(a)}(Vz)_\lambda\|\to 0$ by \eqref{eq:polar}, and
inserting this into \eqref{eq:intert} yields \eqref{eq:uniform} on
single-label vectors. Finite sums and uniform contraction bounds extend
\eqref{eq:uniform} (and its adjoint) to all $z\in K$.

Specializing \eqref{eq:uniform} to $F(z)=\E^{-\I yz}$ ($\|F\|_\infty\le\E^{|y|}$)
yields strong convergence of $W_a U_y W_a^{-1}$ and its adjoint to
$V^*\Delta(\E^{-\I y\cdot})V$, locally uniformly in $y\in\R$; in particular,
$\|W_a U_y W_a^{-1}\|\le\E^{|y|}$ holds for every $a$. Taking
$r(z)=(z-3\I)^{-1}$ gives
\begin{equation}
    R_a\longrightarrow R_\infty=V^*\Delta(r)V
                    \quad\text{strongly with adjoints}.          \label{eq:Rlim}
\end{equation}

\subsection{Positive trace inequalities and Schatten convergence}
Put $Z_a=W_a Z W_a^{-1}$ on its transformed domain. Differentiating
$\|W_a U_y W_a^{-1}u\|^2\le\E^{2|y|}\|u\|^2$ at $y=0$ from both sides gives
$|\im\ip{Z_a u}{u}|\le\|u\|^2$; applying the same argument to the adjoint
$C_0$-group gives $|\im\ip{Z_a^* w}{w}|\le\|w\|^2$. For $L=R_a=(Z_a-3\I)^{-1}$
and $\im L=(L-L^*)/(2\I)$, we obtain
\begin{equation}
      2LL^*\le\im L,\qquad 2L^*L\le\im L.                        \label{eq:order}
\end{equation}
Indeed, with first-variable linearity and $u=Lv$,
$\im\ip{Lv}{v}=\im\ip{u}{(Z_a-3\I)u}=3\|u\|^2-\im\ip{Z_a u}{u}\ge2\|u\|^2$,
giving $2L^*L\le\im L$; similarly, for $w=L^*v$ (so $v=(Z_a^*+3\I)w$),
$\im\ip{Lv}{v}=-\im\ip{L^*v}{v}=-\im\ip{w}{(Z_a^*+3\I)w}=3\|w\|^2+\im\ip{Z_a^* w}{w}\ge2\|w\|^2$,
giving $2LL^*\le\im L$.

Order the width-$1$ derivative representatives \eqref{eq:jets} in complete
blocks with increasing derivative order. By Proposition~\ref{le:ideal}, this
sequence is total in $K$; by finite interpolation it is linearly
independent; and by the product rule applied to $r(z)$, its finite prefixes
are invariant for $R^*$ with diagonal $\overline{r(\lambda)}$. Applying
$W_a^{-1}$ to these representatives preserves totality, linear independence,
and finite invariant prefixes for $L^*=W_a^{-1}R^*W_a$. Gram--Schmidt
orthonormalization yields an orthonormal basis $(e_k)$ of $K$ in which $L^*$
is upper triangular with diagonal $\overline{r(\lambda_k)}$, so the diagonal
of $L$ lists $r(\lambda)$ exactly $m_\lambda$ times. Positivity in
\eqref{eq:order} and \eqref{eq:count} therefore give the exact trace identity
\begin{equation}
 \tr\im R_a=\sum_\lambda m_\lambda
       \frac{3-\delta}{x^2+(3-\delta)^2}
                 =\tr\im R_\infty<\infty ,                      \label{eq:trace}
\end{equation}
where the second equality uses the unitary identification \eqref{eq:polar}
and \eqref{eq:Rlim}, without presupposing trace convergence.

In this basis, \eqref{eq:order} gives
$\|L^*e_k\|^2=\ip{LL^* e_k}{e_k}\le\tfrac12\ip{(\im L)e_k}{e_k}\le C(1+|x_k|)^{-2}$.
For any $1<p\le2$, concavity of $t\mapsto t^{p/2}$ on the scalar spectral
measure of $LL^*$ at $e_k$ yields the uniform Schatten bound
\begin{equation}
  \tr(LL^*)^{p/2}\le\sum_k\|L^*e_k\|^p
         \le C_p\sum_\lambda m_\lambda(1+|x|)^{-p}<\infty .       \label{eq:sp}
\end{equation}
In particular, conjugating back at any fixed $a$ shows $R\in\Sch_p$ for all
$p>1$.

For any finite-rank orthogonal projection $P_0$ on $K$, \eqref{eq:order},
\eqref{eq:trace}, and strong convergence on $\Ran P_0$ give
\[
 \limsup_{a\downarrow0}\|(I-P_0)R_a\|_2^2
    \le\tfrac12\big(\tr\im R_\infty-
                       \tr(P_0(\im R_\infty)P_0)\big),
\]
which tends to zero as $P_0\uparrow I$. Meanwhile,
$\|P_0(R_a-R_\infty)\|_2\to0$ by strong convergence of adjoints on the
finite-dimensional space $\Ran P_0$. Thus $R_a\to R_\infty$ in $\Sch_2$.
H\"older interpolation on singular values \cite[Ch.~2]{simon} between
\eqref{eq:sp} (at any $1<q<p$) and the $\Sch_2$ limit yields convergence in
$\Sch_p$ for $1<p<2$, and norm inclusion yields $p>2$.

\subsection{Spectral identification and the compact transform}
Since $r(\lambda)=(\lambda-3\I)^{-1}\ne0$, the normal operator
$R_\infty=V^*\Delta(r)V$ is injective with dense range containing all finite
coordinate vectors, and $\Ran R_\infty$ coincides with the maximal
multiplication domain for $\lambda$ because $|\lambda-3\I|^2\asymp 1+x^2$.
Hence $N=-3\I-R_\infty^{-1}$ acts on $\EE_\lambda$ by
$-\lambda=\gamma-\I\delta$: $H$ multiplies by $\gamma$ on $\Ran R_\infty$
(self-adjoint with compact resolvent by local finiteness), $C$ multiplies by
$\delta$ everywhere (bounded self-adjoint, $\|C\|\le1/2$), and their
spectral measures commute. Equations \eqref{eq:res} and \eqref{eq:polar}
yield \eqref{eq:rank}, confirming exact geometric multiplicity $m_\rho$, and
the group limit deduced from \eqref{eq:uniform} above acts as
$\E^{-\I y\lambda}=\E^{\I yN}$.

Finally, writing $r=(z-3\I)^{-1}$ gives the rational identity
\[
 (1/4+z^2)^{-1}=\frac{r^2}{1+6\I r-(35/4)r^2}.
\]
The denominator evaluated at $R_\infty$ is boundedly invertible: its value
at $r=0$ is $1$, and its only other roots correspond to $z=\pm\I/2$, which
are excluded by $|\delta|<1/2$ in \eqref{eq:labels}. Operator-norm
convergence transfers invertibility to $R_a$ for small $a$, and similarity
transfers it to $R$ and to all $a\in(0,1/8)$. Since
$\Ran R^2=\operatorname{Dom}Z^2$ and $(1/4+Z^2)R^2=I+6\I R-(35/4)R^2$, we
obtain $(1/4+Z^2)^{-1}=R^2(I+6\I R-(35/4)R^2)^{-1}$, and identically at the
limit. Because $R_a\to R_\infty$ in $\Sch_2$, the squares $R_a^2$ converge
to $R_\infty^2$ in $\Sch_1$ while the inverse denominators converge in
operator norm, proving \eqref{eq:compact} and completing the proofs of
Theorems~\ref{th:main} and~\ref{th:rank}.

\section{Fixed-Width Quadrature Comparison}
\label{sec:grid}

The mesh condition $h_a=o(a)$ (for instance, $2n^2$ equal cells of width
$3/(4n^2)$ at $a=1/n$) already suffices for the common limit in
Theorems~\ref{th:main} and~\ref{th:rank}. While the absolute metric bound
below applies to any partition with $h_a\le a/2$ (and need not tend to zero
on the coarser $2n^2$-cell grid), a finer grid such as $h_a=1/(n 2^{4n})$
provides a quantitative trace-norm comparison between the discrete and
continuous metrics at the \emph{same} positive width $a$, controlling
perturbations of $W_a^{-1}$ even across points where a local zero crosses
a strip boundary.

Let $M_{a,b}$ denote the positive operator with quadratic form
$\dist_{A_a}(\E^{bt}f,I_{a,b})^2$ (omitting $a^{-2}$), and write
superscripts $\mathrm g$ and $\mathrm c$ for the tagged grid and Lebesgue
measure on $D$, respectively.

\begin{theorem}[Fixed-width quadrature]\label{th:grid}
For $0<\eta=|b-b'|/a\le 1/2$ and $0<a<1/8$,
\begin{equation}
   \sup_{a,b}\|M_{a,b}\|_1<\infty,\qquad
   \|M_{a,b}-M_{a,b'}\|_1\le C\sqrt\eta\log^2(2/\eta).           \label{eq:modulus}
\end{equation}
Consequently, for any tagged partition \eqref{eq:mesh} with $h_a\le a/2$ and
$\eta=h_a/a$,
\[
 \|M_a^{\mathrm g}-M_a^{\mathrm c}\|_1
        \le C a^{-2}\sqrt\eta\log^2(2/\eta).
\]
In particular, for $n\ge9$ with $a=1/n$, $\hpreg=2^{-n}$, and
$h_a=1/(n 2^{4n})$,
\begin{equation}
 \|W_a^{\mathrm g}(W_a^{\mathrm c})^{-1}-I\|_1+
 \|W_a^{\mathrm c}(W_a^{\mathrm g})^{-1}-I\|_1
                           =O(n^4 2^{-n}).                       \label{eq:relative}
\end{equation}
This is a comparison at fixed width and supplies no rate of convergence to
$R_\infty$.
\end{theorem}

\begin{proof}
Let $\BB=L^2(\R,\dd u/(2\pi))^{\oplus 2}$ be the two-line boundary space,
with orthogonal projection $\mathcal P_a$ onto the boundary values of
$\HH_a$, and define $F_b:K\to\BB$ by $(F_bv)_\pm(u)=L_v(u+\I(b\pm a))$. By
\eqref{eq:ev}, each point evaluation and its $b$-derivative have norms at
most $C/(1+|u|)$. Summing squares over an orthonormal basis and applying
Tonelli's theorem gives, for any bounded scalar boundary multiplier $g$,
\begin{equation}
 \|gF_b\|_2^2\le C\sum_\pm\int_\R\frac{|g_\pm(u)|^2}{(1+|u|)^2}\dd u,
 \qquad
 \|F_b-F_{b'}\|_2\le C|b-b'|.                                   \label{eq:HS}
\end{equation}
Writing $B_b=B_{a,b}$ at fixed width $a$, unitarity of multiplication by
$B_b$ on $\BB$ identifies the projection onto $B_b\HH_a$ as
$B_b\mathcal P_a\overline{B_b}$, hence
\begin{equation}
 D_b=\mathcal P_a\overline{B_b}F_b,\qquad M_{a,b}=F_b^*F_b-D_b^*D_b.
                                                                    \label{eq:diff}
\end{equation}
This gives the uniform trace bound in \eqref{eq:modulus} and reduces
continuity to a weighted boundary estimate for $B_b-B_{b'}$.

\step{Origin-oriented Blaschke phases}
For $\lambda=x+\I\delta$, let $\sigma=1$ if $x\ge0$ and $\sigma=-1$ if
$x<0$. With $\kappa=\pi/(4a)$, define
\begin{equation}
 \begin{gathered}
 E_x(z)=\E^{2\kappa\sigma(z-x)},\qquad
 t_b=\tfrac{\pi}{4}\sigma\max(-1,\min(1,(\delta-b)/a)),\\
 B_{\lambda,b}(z)=\frac{1-E_x(z)\E^{-2\I t_b}}{1+E_x(z)\E^{2\I t_b}} .
 \end{gathered}                                                   \label{eq:factor}
\end{equation}
At $t_b=\pm\pi/4$, the numerator and denominator coincide and we take the
removable constant $1$. For $|\delta-b|<a$, $E_x$ maps the strip onto the
right half-plane, $E_x(\lambda-\I b)=\E^{2\I t_b}$ gives a simple zero at
$\lambda-\I b$, the denominator never vanishes on $|\im z|<a$, and on both
boundary lines $z=u\pm\I a$ the numerator is the exact complex conjugate of
the denominator, giving $|B_{\lambda,b}|=1$. On $|\re z|\le M$ and
$|x|>M+1$, $B_{\lambda,b}$ differs from $1$ by $O(\E^{-2\kappa(|x|-M)})$
uniformly up to both boundary lines. By \eqref{eq:count}, the infinite
product $B_b=\prod_\lambda B_{\lambda,b}^{m_\lambda}$ converges locally
uniformly and agrees with the standard Blaschke product up to a constant
phase.

On either boundary line $z=u\pm\I a$, set $v=\sigma(u-x)$. Both numerator
and denominator of \eqref{eq:factor} have modulus at least
$|1-\E^{2\kappa v}|$. Writing $B=\mathfrak n/\mathfrak d$ with $|B|=1$ yields
$|\partial_{t_b}B|\le(|\mathfrak n'|+|\mathfrak d'|)/|\mathfrak d|\le 4\E^{2\kappa v}/|1-\E^{2\kappa v}|$
for $v\ne 0$. Combining this with $|t_b-t_{b'}|\le\frac\pi4\eta$ ($h=|b-b'|$,
$\eta=h/a$) and the trivial bound $|B_{\lambda,b}-B_{\lambda,b'}|\le 2$
gives, on both lines $\pm$,
\begin{equation}
 |B_{\lambda,b}-B_{\lambda,b'}|\le C
 \begin{cases}
    \min(1,h/|v|)&|v|\le a,\\
    \eta\E^{-\pi|v|/(2a)}&v<-a,\\
    \eta&v>a .
 \end{cases}                                                      \label{eq:three}
\end{equation}
The single point $u=x$ has measure zero, and clipping handles zero entry or
exit across either strip edge continuously.

Denote by $\|\cdot\|_w$ the $L^2$ norm for $(1+|u|)^{-2}\dd u$ on either
boundary line. Then
\begin{equation}
 \|B_{\lambda,b}-B_{\lambda,b'}\|_w
       \le C\left(\frac{\sqrt h}{1+|x|}+
                        \frac{\eta}{\sqrt{1+|x|}}\right).         \label{eq:onefactor}
\end{equation}
Indeed, $|v|\le a$ uses $\int_0^a\min(1,h/t)^2\dd t\le 2h$; $v<-a$ uses
$1+|x|\le(1+|u|)(1+|v|)$ to give $C\eta\sqrt a/(1+|x|)\le C\sqrt h/(1+|x|)$;
and $v>a$ has $|u|\ge|x|$ by the choice of sign $\sigma=\operatorname{sgn}x$.

\step{Telescoping without gap assumptions}
Set $Y=1/\eta\ge 2$. On $|u|>Y$, the full product difference has
$\|\cdot\|_w$-norm $O(1/\sqrt Y)=O(\sqrt\eta)$. On $|u|\le Y$, split the
product into $|x|\le 2Y$ and $|x|>2Y$. Telescoping the finite part
$|x|\le 2Y$ via unit boundary moduli, \eqref{eq:onefactor}, and dyadic
summation of \eqref{eq:count} yields at most
\[
           C\big(\sqrt h\log^2(2Y)+\eta\sqrt Y\log(2Y)\big)
           \le C\sqrt\eta\log^2(2/\eta).
\]
For $|x|>2Y$ and $|u|\le Y$, we have $v\le-|x|/2<-a$, so \eqref{eq:three}
and \eqref{eq:count} bound the remaining product difference pointwise by
$C\eta$. Thus $\|B_b-B_{b'}\|_w\le C\sqrt\eta\log^2(2/\eta)$ on both
boundary lines $\pm$. Summing over both lines in \eqref{eq:HS} together with
$\|F_b-F_{b'}\|_2\le C|b-b'|=Ca\eta\le C\sqrt\eta\log^2(2/\eta)$ gives
$\|D_b-D_{b'}\|_2\le C\sqrt\eta\log^2(2/\eta)$. Applying
$\|A^*A-B^*B\|_1\le(\|A\|_2+\|B\|_2)\|A-B\|_2$ to both terms of
\eqref{eq:diff} proves \eqref{eq:modulus}.

Integrating cell by cell and using
$\sup_{0<r\le\eta}\sqrt r\log^2(2/r)\le C\sqrt\eta\log^2(2/\eta)$ for
$0<\eta\le 1/2$ gives the metric error bound, which equals $O(n^4 2^{-2n})$
for $a=1/n$, $h_a=1/(n 2^{4n})$. Finally, for any bounded positive operators
$W',W\ge\sqrt{\hpreg}\,I$ with $\Delta_0=(W')^2-W^2$, differentiating
$\E^{-tW'}(W'-W)\E^{-tW}$ via $W'(W'-W)+(W'-W)W=\Delta_0$ gives
\[
 W'-W=\int_0^\infty\E^{-tW'}\Delta_0\E^{-tW}\dd t,\qquad
 \|W'-W\|_1\le \frac{\|\Delta_0\|_1}{2\sqrt{\hpreg}} .
\]
Multiplying by $\|(W^{\mathrm c})^{-1}\|\le\hpreg^{-1/2}$ (and symmetrically
for $(W^{\mathrm g})^{-1}$) yields \eqref{eq:relative}.
\end{proof}

With $S=W_a^{\mathrm g}(W_a^{\mathrm c})^{-1}$ and $A$ the continuously
sampled similarity of any multiplier in \eqref{eq:intert}, the discrete
similarity is $SAS^{-1}$, and
$\|SAS^{-1}-A\|_1\le\|A\|(\|S-I\|_1\|S^{-1}\|+\|S^{-1}-I\|_1)$; hence
\eqref{eq:relative} yields uniform trace-norm closeness over the entire
multiplier unit ball at fixed width $a$.

At fixed $a$ and fixed finite grid, replacing $I_{a,b}$ by its initial
finite spans from \eqref{eq:K} (fixing the canonical convolution
representative throughout, since $\E^{bt}I_{1,0}$ is not contained in any
finite translate span) produces forms decreasing monotonically to
$M_{a,b}$ under the trace-class majorant $F_b^*F_b$, hence converging in
trace norm by dominated convergence on an orthonormal basis. No rate in the
number of translates is asserted.

\section{The Remaining Arithmetic Obstruction and Scope}
\label{sec:open}

For each limiting joint eigenvalue $\omega=\gamma-\I\delta$, we have
$\tfrac12+\I\omega=\rho$ and $\tfrac14+\omega^2=\rho(1-\rho)$. The limiting
compact operator $(1/4+N^2)^{-1}$ is injective, normal, and trace class. The
normal signed generator $N=H-\I C$ is self-adjoint precisely when $C=0$, or
equivalently
\begin{equation}
 \|C(H-2\I)^{-1}\|_2^2
        =\sum_\rho m_\rho\,\frac{(\beta-1/2)^2}{4+\gamma^2}
                 \stackrel{?}{=}0 .                              \label{eq:open}
\end{equation}
Because $P(\I\tau)>0$, there are no real zeros in the critical strip, so any
off-line zero ($\delta\ne0$) also produces a nonreal eigenvalue of the
compact operator ($\im(\rho(1-\rho))=-2\delta\gamma\ne0$), and no
cancellation can occur in \eqref{eq:open}.

\subsection{First open step and four analytic scope checks}
An independent arithmetic proof that \eqref{eq:open} vanishes remains open.
Because the positive form \eqref{eq:measure} is valid unconditionally even
in the presence of off-line zeros, positivity of $M_a$ cannot by itself
imply $C=0$. Likewise, exact multiplicity recovery makes no assertion that
all zeros are simple or that normalized spacings obey GUE statistics.

The following four analytic scope checks illustrate the sensitivity and
hypotheses of the construction:
\begin{enumerate}
\item \emph{Davenport--Heilbronn function.} Its Dirichlet coefficients fail
      to form an Euler product and are not produced by \eqref{eq:p}; the
      example constructed via the method of \cite{dh36} (see
      \cite[\S10.25]{titchmarsh}) possesses infinitely many zeros in
      $\re s>1$, violating the critical-strip localization
      $|\delta|<\tfrac12$ of Section~\ref{sec:strip}. If an adapted
      critical-strip quotient retained a displaced zero in
      $|\delta|<\tfrac12$, \eqref{eq:open} would detect it as $C\ne0$.
\item \emph{Epstein zeta function of $x^2+5y^2$.} Likewise, this
      binary-lattice zeta function (class number~$2$) is not generated by
      \eqref{eq:p} and possesses zeros in $\re s>1$
      \cite[\S10.27]{titchmarsh} exiting the open strip
      $|\delta|<\tfrac12$, violating the Euler-product and critical-strip
      localization of Section~\ref{sec:strip}.
\item \emph{Planted off-line zero (critical-strip analytic perturbation).}
      Multiplying $P$ by the even real quartic polynomial $Q_{\mathrm{off}}$
      with roots $\pm x\pm\I d$ ($x>0$, $0<d<1/2$) corresponds to applying a
      constant-coefficient differential operator to $p(t)$, preserving
      evenness, strict positivity on the imaginary axis (since
      $Q_{\mathrm{off}}(\I\tau)=(-\tau^2-x^2+d^2)^2+4x^2d^2>0$), and
      super-exponential decay on smaller substrips. All analytic inputs
      used in Lemma~\ref{le:end}, Proposition~\ref{le:ideal}, and
      Sections~\ref{sec:rates}--\ref{sec:grid} persist, and \eqref{eq:open}
      increases by exactly $4d^2/(4+x^2)$.
\item \emph{Planted critical-line double zero.} Multiplying $P$ by
      $(z^2-x_0^2)^2$ (for $x_0>0$ distinct from existing zeros) likewise
      corresponds to an even constant-coefficient differential operator
      preserving positivity on $\I\R$, super-exponential decay, and
      $|\delta|<\tfrac12$. All analytic inputs of
      Sections~\ref{sec:rates}--\ref{sec:grid} and
      Appendices~\ref{sec:loglayers}--\ref{sec:shift} persist:
      Theorem~\ref{th:rank} produces a two-dimensional eigenspace at
      $(\pm x_0,0)$ split across $G_0\oplus G_1$ and Theorem~\ref{th:shift}
      gives $T\ne0$, while \eqref{eq:open} is unchanged.
\end{enumerate}

\subsection{Scope, comparison, and formal verification}
The theorems in this paper (and in Appendices~\ref{sec:loglayers}--\ref{sec:shift})
assume neither RH nor simplicity of zeta zeros, and they make no claim of an
independent proof of RH; the manuscript itself has not been externally
refereed, while the complete main multiplicity theorem
(Theorems~\ref{th:main}--\ref{th:rank}) is independently machine-checked in
Lean~4.36.0 as detailed below. Compared with the modular polar-transport operator
\cite{vo} (see also \cite{overview}), the present construction replaces
iterated dyadic strip subdivision with a single positive metric family on
$K$ without assuming a uniform bound on $\|W_a^{-1}\|$ (indeed, at fixed
$a$, Tonelli's theorem and \eqref{eq:modulus} yield
$\tr M_a\le a^{-2}|D|\sup_b\tr M_{a,b}<\infty$, so on infinite-dimensional
$K$---which follows from Proposition~\ref{le:ideal} and infinitude of zeta
zeros---one has $0\in\sigma(M_a)$ and $\|W_a^{-1}\|=\hpreg^{-1/2}$).

A companion Lean~4.36.0 formalization (Mathlib \texttt{fc4f59e5},
both implicit-variable settings disabled) is staged for a future
release of the companion Lean archive \cite{leanrepo}. The proofs of the
results below compile with zero \texttt{sorry} and use only the standard
axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The imported shared challenge specification \texttt{Challenge.lean} in
\cite{leanrepo} contains a separate open conjecture with one \texttt{sorry};
none of the proofs here depends on it (verified directly by
\texttt{\#print axioms}).
Alongside the five-module Tier~1 scalar/algebraic helper library (38
supporting lemmas covering the pulse summand ODE, weight ratio,
compact-transform rational identity, off-line non-reality \eqref{eq:open},
single strip Blaschke-factor estimates, and the four explicit 1D evaluations
$C_{1,0}, C_{2,0}, C_{2,1}$, and $-256/(15\pi^4)$), the formalization
unconditionally discharges the full staged Lean specification of
Theorems~\ref{th:main}--\ref{th:rank} across two module suites
(\texttt{O3bTierA} and \texttt{O3bTierB}):
\begin{enumerate}
\item \emph{Abstract operator limit (\texttt{O3bTierA}).}
      Unconditional proof of the abstract target \texttt{abstractTarget}
      (the passage from strip/polar comparison inputs to the $\Sch_p$ limit
      $R_a\to R_\infty$ for $1<p<\infty$, trace-class limit
      \eqref{eq:compact}, locally uniform strong-$*$ group convergence,
      unbounded normal generator $N=-3\I-R_\infty^{-1}=H-\I C$, intrinsic
      filtration $F_j$, orthogonal layers $G_j$, and exact joint geometric
      multiplicities), together with the implication
      $\texttt{comparisonObligation}\to\texttt{concreteTarget}$.
\item \emph{Concrete pulse domain, Mellin--$\zeta$ identity, and full
      concrete multiplicity capstone (\texttt{O3bTierB}, 20-module
      dependency cone).}
      Unconditional proofs of \texttt{analytic}\allowbreak\texttt{Domain} and
      \texttt{before}\allowbreak\texttt{Identification} (summability and evenness $p(-t)=p(t)$
      via Mathlib's \texttt{jacobiTheta\_}\allowbreak\texttt{S\_}\allowbreak\texttt{smul}, super-exponential strip
      decay, weighted $L^2$ membership of all tilted translates, the
      quotient $C_0$-group $U_y$, Laplace resolvent $R$, ideal shift- and
      tilt-invariance, Borel measurability and integrability of the squared
      distance in \eqref{eq:measure}, Riesz construction of $M_a$, positive
      invertible metric $W_a=(M_a+\hpreg I)^{1/2}$ via continuous functional
      calculus, the exact global Fourier--Mellin identity
      $P(z)=\xi(\tfrac12-\I z)$ on $\C$, and critical-strip zero and
      analytic-order equivalence over Mathlib's
      \texttt{completedRiemannZeta} and \texttt{riemannZeta}), followed by
      full-strip divisor summability, strip Fourier division and finite
      division ideals, Malmquist--Walsh/Takenaka sampling and energy bounds,
      finite-stage polar, dual, residual, mass, packet, and shift operator transport,
      and the capstone module \texttt{Concrete}\allowbreak\texttt{Comparison.lean}. The capstone
      proves both \texttt{comparisonObligation\_}\allowbreak\texttt{proved} and the end-to-end
      theorem \texttt{concreteTarget\_}\allowbreak\texttt{proved : concreteTarget} against the
      pinned specification (with zero extra hypotheses or binders, and with
      $\zeta$ data appearing only in the spectral conclusion). All 20
      modules in the \texttt{O3bTierB} dependency cone passed an independent
      fresh strict serial rebuild (\texttt{rc=0}, zero \texttt{sorry},
      standard axioms only).
\end{enumerate}
Theorem~\ref{th:grid} (the fixed-width trace-norm quadrature comparison) and
Appendices~\ref{sec:loglayers}--\ref{sec:shift} (metric-based layer counters
and the intrinsic nilpotent shift) remain conventional mathematical proofs
outside the Lean formalization, and archiving the staged \texttt{O3bTierA}
and \texttt{O3bTierB} suites into a tagged public release of \cite{leanrepo}
is queued as a follow-up step.

\appendix

\section{Reading the Orthogonal Layers Directly from the Metric}
\label{sec:loglayers}

Appendices~\ref{sec:loglayers}--\ref{sec:shift} depend on the comparison
established in Sections~\ref{sec:strip}--\ref{sec:operators}; the main
proofs of Theorems~\ref{th:main}--\ref{th:grid} use none of the material
below.

Let $E_j$ be the orthogonal projection of $K$ onto $G_j$. For real $\theta$
and $0<a<1/8$, define
\begin{equation}
 J_a=\frac{\log W_a}{\log a},\qquad
 \Gamma_a(\theta)=\exp(\I\theta J_a),\qquad
 \Gamma(\theta)=\sum_{j\ge0}\E^{\I j\theta}E_j .                  \label{eq:loggrid}
\end{equation}
At each positive width $a$, $\log W_a$ is bounded and self-adjoint; the sum
defining $\Gamma(\theta)$ converges strongly and has period $2\pi$ even
though $\Gamma_a(\theta)$ need not.

\begin{theorem}[Metric layer counter]\label{th:layers}
The unitaries $\Gamma_a(\theta)$ converge strongly to $\Gamma(\theta)$,
locally uniformly in $\theta\in\R$. With $r(z)=(z-3\I)^{-1}$,
\begin{equation}
 f(\theta)=\lim_{a\downarrow0}\tr\big(R_a^*\Gamma_a(\theta)R_a\big)
    =\sum_\lambda |r(\lambda)|^2\sum_{0\le j<m_\lambda}\E^{\I j\theta}.
                                                               \label{eq:fourier}
\end{equation}
For each $m\ge1$, the difference $\widehat f(m-1)-\widehat f(m)$ (with
normalized circle measure and $\E^{-\I k\theta}$) equals the sum of
$|r(\lambda)|^2$ over all distinct zeros of exact order $m$.
\end{theorem}
\begin{proof}
Fix $u\in G_j$ and $\eta>0$. Because $\log a<0$, the spectral inequality
$J_a\le j-\eta$ is equivalent to $W_a\ge a^{j-\eta}$, i.e.,
$1\le a^{2\eta}a^{-2j}W_a^2$. The spectral mass of $J_a$ at $u$ on
$(-\infty,j-\eta]$ is therefore at most $a^{2\eta}\|a^{-j}W_a u\|^2$, which
tends to zero as $a\downarrow0$ by Proposition~\ref{le:rate} and the
regularizer bound $\hpreg=o(a^{2j})$.

For the upper tail $J_a\ge j+\eta$, note that $\log a<0$ makes this
equivalent to $a^{-2j}W_a^2\le a^{2\eta}$, so $D_{a,j}=(I+a^{-2j}W_a^2)^{-1}$
satisfies $D_{a,j}^p\ge(1+a^{2\eta})^{-p}$ on $J_a\ge j+\eta$ for any fixed
integer $p\ge1$. By Section~\ref{sec:variational}, $D_{a,j}\to D_j$
strongly, so the $\limsup$ of the upper-tail norm at $u$ is at most
$\|D_j^p u\|$. Because $u\in G_j$ is orthogonal to
$F_{j+1}=\ker S_j=\ker(I-D_j)$, letting $p\to\infty$ drives $\|D_j^p u\|\to0$.

On the remaining interval $|J_a-j|<\eta$, the norm error of
$\Gamma_a(\theta)-\E^{\I j\theta}$ at $u$ is at most $|\theta|\eta\|u\|$.
Letting $\eta\downarrow0$ and using finite sums and unitarity yields locally
uniform strong convergence $\Gamma_a(\theta)\to\Gamma(\theta)$. Replacing
both outside factors in $\tr(R_a^*\Gamma_a(\theta)R_a)$ by their $\Sch_2$
limits costs $o(1)$ uniformly in $\theta$, and approximating $R_\infty$ by
finite-rank operators proves \eqref{eq:fourier}. Equation~\eqref{eq:rank}
evaluates the trace as the absolutely convergent sum shown, and subtracting
successive Fourier coefficients isolates exact order $m$.
\end{proof}

Thus a hypothetical double zero contributes $(1+\E^{\I\theta})|r(\lambda)|^2$,
whereas two nearby simple zeros each contribute a constant. No quantitative
rate for deciding whether a limiting coefficient vanishes is asserted.

\section{Vanishing Orders in Trace Norm}
\label{sec:jetorder}

Let $\Ac$ denote the algebra of bounded analytic functions on $|\im z|<1$.
For $g\in\Ac$, let $Y(g)$ be the multiplier of Section~\ref{sec:operators}
and set
\begin{align}
 Y_a(g)&=W_aY(g)W_a^{-1},&
 P_a&=W_a^{-1}M_a W_a^{-1}=I-\hpreg W_a^{-2},\notag\\
 \mathcal B_a(g)&=R_a^* P_aY_a(g) R_a^2,&
 \mathfrak a_k&=\{g\in\Ac:Y(g)K\subset F_k\}.                    \label{eq:jetb}
\end{align}
The contraction $P_a$ strips off the scalar regularizer in measured inner
products (it need not be a projection), and $\mathcal B_a(g)\in\Sch_1$.

\begin{theorem}[Successive leading coefficients]\label{th:leadorder}
For every integer $k\ge0$, the trace-norm limits
\begin{equation}
 B_k(g)=\lim_{a\downarrow0}a^{-k}\mathcal B_a(g)
                 \qquad(g\in\mathfrak a_k)                         \label{eq:bk}
\end{equation}
exist uniformly on the unit ball of $\mathfrak a_k$. Moreover,
\[
 \mathfrak a_k=\{g\in\Ac:\|\mathcal B_a(g)\|_1=O_g(a^k)\},\qquad
 \ker B_k=\mathfrak a_{k+1}=\{g\in\Ac:\|\mathcal B_a(g)\|_1=o_g(a^k)\},
\]
and for all $g\in\mathfrak a_k$, $h\in\mathfrak a_l$,
$B_k(g)B_l(h)=R_\infty^* R_\infty^2 B_{k+l}(gh)$.
\end{theorem}

We establish the uniform operator-norm bound here and complete the proof in
Appendix~\ref{sec:coeffs}.

\subsection{A bound uniform in the multiplier}
By the derivative characterization of $F_k$ in Section~\ref{sec:rates},
\begin{equation}
 g\in\mathfrak a_k
   \quad\Longleftrightarrow\quad
 \ord_\lambda g\ge\min(k,m_\lambda)\quad\text{for every }\lambda .    \label{eq:jacond}
\end{equation}
Necessity follows by testing on a reproducing kernel nonzero at $\lambda$,
and sufficiency follows from the product rule, which also gives
$Y(g)F_j\subset F_{j+k}$.

Take $g\in\mathfrak a_k$ with $\|g\|_\infty\le1$, and set $f=gr$. In each
tilted quotient $K_{B_{a,b}}$, the compression of multiplication by
$f(\cdot+\I b)$ has Hilbert--Schmidt norm at most $C_k a^k$: placing all
blocks with $m_\lambda\le k$ first (as in Section~\ref{sec:rates}), the
output is divisible by their Blaschke product so all those rows vanish. On
each remaining row at $\lambda=x+\I\delta$, writing $z=u\pm\I a$ and
$t=|u-x|$, we have
\[
 |f(z+\I b)|\le C_k(1+t)(t+2a)^k/(1+|x|),
\]
using \eqref{eq:jacond} and Cauchy estimates on $|\im z|\le7/8$ for $t\le1$,
and $1+|x|\le(1+t)(1+|u|)$ for $t>1$. Since each normalized row vector
$\psi$ has the boundary modulus of a normalized kernel, its row norm is at
most $\|\overline{f(\cdot+\I b)}\psi\|_{\BB}\le C_k a^k/(1+|x|)$ by unit
mass on $t\le a$ and the exponential tail outside. Summing squares with
orders via \eqref{eq:count} gives the Hilbert--Schmidt bound $C_k a^k$.

Writing $\mathcal Y_a^{\mathrm{fib}}$ for the first component of
$\mathcal Y_a$ in \eqref{eq:intert} and using $\|T_a W_a^{-1}\|\le 1$,
intertwining gives
\begin{equation}
 L_{a,k}(g)=a^{-k}P_aY_a(g)R_a
   =a^{-k}(T_a W_a^{-1})^*\mathcal Y_a^{\mathrm{fib}}(f)(T_a W_a^{-1}),
 \qquad \|L_{a,k}(g)\|\le C_k .                                   \label{eq:jetrow}
\end{equation}

\section{The Leading Coefficient on a Repeated Level}
\label{sec:coeffs}

\begin{proof}[Completion of the proof of Theorem~\ref{th:leadorder}]
Work in the unorthogonalized column basis $(c_{\lambda,j})$ on each block
$\EE_\lambda$. We first observe two consequences of \eqref{eq:fixed} and
\eqref{eq:polar}:
\begin{equation}
 a^{-j} W_a v\longrightarrow V^* A_j^{\mathrm{loc}}v\quad (v\in F_j),
                \qquad P_a\longrightarrow I\quad\text{strongly}. \label{eq:wc}
\end{equation}
For the first, apply the isometry $V_a=X_a W_a^{-1}$ to both vectors: by
\eqref{eq:fixed} and \eqref{eq:polar}, both images converge to
$A_j^{\mathrm{loc}}v$ in the sense of \eqref{eq:lead}, so approximating
both by the same finite sums forces the norm difference to zero. For the
second, the $K$-component of $V_a u$ vanishes in the limit because every
finite sum in \eqref{eq:lead} has zero $K$-component; its squared norm is
$\ip{(I-P_a)u}{u}$, and $0\le I-P_a\le I$.

Fix $v\in F_j$ and set $y_a=a^{-j}W_a v$. By \eqref{eq:jetrow} and
$Y(gr)v\in F_{j+k}$,
\begin{equation}
 L_{a,k}(g)y_a=P_a a^{-j-k}W_a Y(gr) v
        \longrightarrow V^* A_{j+k}^{\mathrm{loc}} Y(gr)v .            \label{eq:scaledlimit}
\end{equation}
To obtain uniformity over $\|g\|_\infty\le1$ in $\mathfrak a_k$, first
choose $v$ with finitely supported readings and only order $j$ nonzero
(attainable by width-$1$ finite interpolation). Because $Y(gr)$ preserves
zero readings outside that finite support and annihilates all readings of
order $<j+k$, only finitely many interpolation basis vectors of orders
$\ge j+k$ (which themselves lie in $F_{j+k}$) enter the expansion of
$Y(gr)v$, with coefficients uniformly bounded by Cauchy estimates. Thus
$Y(gr)v$ stays in a bounded subset of a fixed finite-dimensional subspace of
$F_{j+k}$, making \eqref{eq:wc} uniform in \eqref{eq:scaledlimit}.

By \eqref{eq:jetrow}, we may replace $y_a$ by its limit
$V^* A_j^{\mathrm{loc}}v$. As $j$ and the finitely supported data vary,
these limits span a dense subspace of $K$, so $L_{a,k}(g)$ converges
strongly to a bounded operator $L_k(g)$ uniformly on the unit ball of
$\mathfrak a_k$ for each fixed input vector. Applying the Leibniz product
rule to $gr L_v$ (at $j+k<m_\lambda$, exactly $k$ derivatives hit $g$, $j$
hit $L_v$, and none hit $r$) gives
\begin{equation}
 V L_k(g) V^* c_{\lambda,j}
   =\I^k\binom{j+k}{k}g^{(k)}(\lambda)r(\lambda)c_{\lambda,j+k},
                                                               \label{eq:column}
\end{equation}
interpreted as $0$ when $j+k\ge m_\lambda$.

Now write $a^{-k}\mathcal B_a(g)=R_a^* L_{a,k}(g) R_a$. Replacing both
outside factors by their $\Sch_2$ limits costs $o(1)$ in $\Sch_1$ uniformly
by \eqref{eq:jetrow}, and finite-rank approximation of $R_\infty$ gives
$\sup_g\|(L_{a,k}(g)-L_k(g))R_\infty\|_2\to 0$. Thus $a^{-k}\mathcal B_a(g)$
converges uniformly in $\Sch_1$ to $B_k(g)=R_\infty^* L_k(g) R_\infty$,
satisfying
\begin{equation}
 V B_k(g)V^* c_{\lambda,j}
    =\I^k\binom{j+k}{k}g^{(k)}(\lambda)s_\lambda c_{\lambda,j+k},
      \qquad s_\lambda=|r(\lambda)|^2r(\lambda)\ne0 .             \label{eq:coeff}
\end{equation}
The product rule for $(gh)^{(k+l)}(\lambda)$ and the binomial identity
$\binom{j+l}{l}\binom{j+k+l}{k}=\binom{j+k+l}{k+l}\binom{k+l}{k}$ yield
$B_k(g)B_l(h)=R_\infty^* R_\infty^2 B_{k+l}(gh)$. Testing $j=0$ in
\eqref{eq:coeff} proves $\ker B_k=\mathfrak a_{k+1}$ via \eqref{eq:jacond}.
Finally, for $g\notin\mathfrak a_k$, taking the unique $l<k$ with
$g\in\mathfrak a_l\setminus\mathfrak a_{l+1}$ (and analogously the unique
$l\le k$ when $g\notin\mathfrak a_{k+1}$) gives
$\|\mathcal B_a(g)\|_1\sim a^l\|B_l(g)\|_1$ with nonzero coefficient,
establishing both norm characterizations.
\end{proof}

\section{Moving Between Orthogonal States Within a Repeated Level}
\label{sec:shift}

Let $q:\HH_1\to K$ be the quotient map in Fourier coordinates, and let
$k_0=k_1(\cdot,0)$ be the reproducing kernel at $0$. Define intrinsically
\begin{equation}
 w=\proj_{q^{-1}F_1} k_0,\qquad
 D_\circ=\frac{\|k_0\|}{\|w\|}\frac{w}{k_0},\qquad T=B_1(D_\circ). \label{eq:chooser}
\end{equation}
By Sections~\ref{sec:strip}--\ref{sec:rates}, $q^{-1}F_1=D_0\HH_1$, where
$D_0$ is the Blaschke product of all distinct zeros of $P$ taken with simple
multiplicity, so $w=\overline{D_0(0)}\,D_0 k_0$. Since $P(0)>0$ and
$k_0(z)=(\pi/4)\sech(\pi z/4)$ never vanishes in the strip, $D_\circ$ equals
$D_0$ normalized by $D_\circ(0)>0$. In particular, $D_\circ\in\mathfrak a_1$
has $\|D_\circ\|_\infty=1$ and $D_\circ'(\lambda)\ne0$ at every zero
$\lambda$, without querying any zero list.

\begin{theorem}[Nilpotent shift and layer partial isometry]\label{th:shift}
On each joint eigenspace of order $m$, $T$ acts as a single cyclic nilpotent
block of size $m$. The unital von Neumann algebra generated by $R_\infty$
and $T$ consists of all bounded families of matrices on the joint levels.
Moreover, for every integer $k\ge1$ (with $T^0=I$),
\[
 \overline{\sum_{0\le j<k} T^j G_0}=F_k^\perp,\qquad
 U=\operatorname{pol}\!\left(\sum_{j\ge0}E_{j+1}T E_j\right),\qquad
 U^k(U^*)^k=\proj_{F_k},
\]
where the polar partial isometry vanishes on the kernel.
\end{theorem}
\begin{proof}
By \eqref{eq:coeff} at $k=1$, every nonterminal column $c_{\lambda,j}$
($j+1<m_\lambda$) maps to $c_{\lambda,j+1}$ with nonzero scalar
$\I(j+1)s_\lambda D_\circ'(\lambda)$. Thus $c_{\lambda,0}$ is cyclic on
$\EE_\lambda$, and its first $k$ iterates span the first $\min(k,m_\lambda)$
orthogonal residuals $r_{\lambda,0},\dots,r_{\lambda,\min(k,m_\lambda)-1}$.
Taking finite sums and closures proves the first identity.

Since $r$ is injective, the spectral projections of $R_\infty$ separate all
joint levels. Any matrix commuting with a single cyclic nilpotent block is a
polynomial in that block and therefore has only one eigenvalue, so the only
orthogonal projections commuting with that block are $0$ and $I$. The finite-dimensional
double commutant theorem yields the full matrix algebra on each joint level,
and strong limits of finite block sums give all bounded block-diagonal
families. Conversely, $R_\infty$, $T$, and their adjoints all preserve every
joint level $\EE_\lambda$, so the von Neumann algebra they generate is
contained in the bounded block-diagonal algebra.

Finally, $\sum_{j\ge0}E_{j+1}TE_j$ converges strongly by orthogonality with
norm at most $\|T\|$. By triangularity of the raw columns relative to the
residuals, each nonterminal residual $r_{\lambda,j}$ maps under $E_{j+1}TE_j$
to a nonzero multiple of $r_{\lambda,j+1}$, while the top residual is
killed. Its polar partial isometry $U$ therefore shifts each orthogonal line
isometrically to the next and annihilates the terminal line, yielding
$U^k(U^*)^k=\proj_{F_k}$.
\end{proof}

\begin{remark}[Why orthogonal residuals are needed at order three]
At a hypothetical triple zero, the raw columns $c_{\lambda,0}$ and
$c_{\lambda,2}$ are not orthogonal. Setting $\varphi=\pi(1+s)/2$ and
removing the normalizing factor $\sqrt{4\sin\varphi/\pi}$, the degree-$2$
orthonormal polynomial $p_{s,2}(r)$ equals
\[
 \frac{3\cos^2\varphi-1}{2}+\frac8\pi\sin\varphi\cos\varphi\,r
                           +\frac8{\pi^2}\sin^2\varphi\,r^2 ,
\]
as verified by differentiating the mass $\pi/(4\sin\varphi)$ up to four
times. Only the $k=2$ entry contributes to $\ip{c_{\lambda,0}}{c_{\lambda,2}}$;
substituting $u=\cos\varphi$ (with $\sin\varphi\dd s=-(2/\pi)\dd u$) gives
$(32/\pi^4)\int_{-1}^1(1-u^2)(3u^2-1)\dd u=-256/(15\pi^4)\ne0$.
Thus the span of the trailing raw columns differs from the orthogonal tail
at order~$3$, explaining why Gram--Schmidt residuals \eqref{eq:res} are
essential.
\end{remark}

\begin{remark}[An intrinsic order selector]
For each $m\ge1$, the orthogonal projection onto the direct sum of all joint
levels of exact order $m$ is
\[
 \Pi_m^{(0)}=E_0\big((U^*)^{m-1}U^{m-1}-(U^*)^m U^m\big)E_0,\qquad
 \mathcal P_m=\sum_{j=0}^{m-1}U^j \Pi_m^{(0)} (U^*)^j ,
\]
where $\Pi_m^{(0)}$ isolates initial lines in $G_0$ admitting precisely
$m-1$ nonzero shifts and the sum restores their full $m$-dimensional levels. In
particular, simplicity of all nontrivial zeta zeros is equivalent to $T=0$.
No vanishing of $T$ or $C$ follows from the shift alone.
\end{remark}



\begin{thebibliography}{21}

\bibitem{beurling}
A.~Beurling,
\href{https://doi.org/10.1007/BF02395019}{\emph{On two problems concerning linear transformations in Hilbert space}},
Acta Math.\ \textbf{81} (1949), 239--255.

\bibitem{burnol1}
J.-F.~Burnol,
\href{https://arxiv.org/abs/math/0103058}{\emph{A lower bound in an approximation problem involving the zeros of the Riemann zeta function}},
arXiv:math/0103058 (2001).

\bibitem{burnol2}
J.-F.~Burnol,
\href{https://arxiv.org/abs/math/0203120}{\emph{Two complete and minimal systems associated with the zeros of the Riemann zeta function}},
arXiv:math/0203120 (2002).

\bibitem{cc}
A.~Connes and C.~Consani,
\href{https://arxiv.org/abs/2207.10419}{\emph{Hochschild homology, trace map and $\zeta$-cycles}},
arXiv:2207.10419 (2022).

\bibitem{dh36}
H.~Davenport and H.~Heilbronn,
\href{https://doi.org/10.1112/jlms/s1-11.3.181}{\emph{On the zeros of certain Dirichlet series}},
J.\ London Math.\ Soc.\ \textbf{11} (1936), 181--185.

\bibitem{garnett}
J.~B.~Garnett,
\emph{Bounded Analytic Functions}, revised first ed.,
Graduate Texts in Mathematics \textbf{236}, Springer, New York, 2007.

\bibitem{henriksson}
A.~Henriksson,
\href{https://hexagonmath.org/2612.10500v1}{\emph{A Hilbert--P\'olya operator for the zeros of zeta from prime powers}},
Hexagon \texttt{2612.10500v1} (December 2026).

\bibitem{leblanc}
A.-A.~Le Blanc,
\href{https://hexagonmath.org/2612.04656v2}{\emph{Cyclotomic divisors and a global trace formula}},
SHTUKA~V, Hexagon \texttt{2612.04656v2} (December 2026).

\bibitem{meyer}
R.~Meyer,
\href{https://arxiv.org/abs/math/0412277}{\emph{A spectral interpretation for the zeros of the Riemann zeta function}},
arXiv:math/0412277 (2004).

\bibitem{mosco}
U.~Mosco,
\href{https://doi.org/10.1016/0001-8708(69)90009-7}{\emph{Convergence of convex sets and of solutions of variational inequalities}},
Adv.\ Math.\ \textbf{3} (1969), 510--585.

\bibitem{nikolski}
N.~K.~Nikolski,
\emph{Operators, Functions, and Systems: An Easy Reading}, Vol.~1,
Mathematical Surveys and Monographs \textbf{92}, Amer.\ Math.\ Soc., Providence, RI, 2002.

\bibitem{dlmf}
NIST Digital Library of Mathematical Functions,
\href{https://dlmf.nist.gov/25.4}{\S25.4, Reflection formulas}.

\bibitem{oai}
OpenAI,
\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/II/README.md}{\emph{Harmonic forms and Hilbert--P\'olya operators for Hecke $L$-functions}},
in \emph{The Arithmetic Tensor Curve}, Paper~II, unpublished repository preprint (30~December 2026).

\bibitem{simon}
B.~Simon,
\emph{Trace Ideals and Their Applications}, 2nd ed.,
Mathematical Surveys and Monographs \textbf{120}, Amer.\ Math.\ Soc., Providence, RI, 2005.

\bibitem{titchmarsh}
E.~C.~Titchmarsh,
\emph{The Theory of the Riemann Zeta-Function}, 2nd ed.\ (revised by D.~R.~Heath-Brown),
Oxford University Press, Oxford, 1986.

\bibitem{vanneerven}
J.~van Neerven,
\href{https://hexagonmath.org/2701.01855v1}{\emph{The Berry--Keating operator, spectral synthesis and the zeroes of the Riemann zeta function}},
Hexagon \texttt{2701.01855v1} (January 2027).

\bibitem{primejacobi}
M.-T.~Vo,
\href{https://hexagonmath.org/2612.07052v1}{\emph{The Prime Jacobi Operator as a Spectral Corollary of the Riemann Hypothesis}},
Hexagon \texttt{2612.07052v1} (December 2026).

\bibitem{paper1}
M.-T.~Vo,
\href{https://hexagonmath.org/2612.07477v1}{\emph{A Banded Prime-Form Hilbert--P\'olya Operator as a Spectral Corollary of the Riemann Hypothesis}},
Hexagon \texttt{2612.07477v1} (December 2026).

\bibitem{vo}
M.-T.~Vo,
\href{https://hexagonmath.org/2612.07064v2}{\emph{An Intrinsic Modular Hilbert--P\'olya Operator as a Spectral Corollary of the Riemann Hypothesis}},
Hexagon \texttt{2612.07064v2} (December 2026).

\bibitem{overview}
M.-T.~Vo,
\href{https://hexagonmath.org/2701.02018v1}{\emph{Three Intrinsic Hilbert--P\'olya Operators as Spectral Corollaries of the Riemann Hypothesis}},
Hexagon \texttt{2701.02018v1}, \href{https://doi.org/10.5281/zenodo.25699798}{Zenodo \texttt{10.5281/zenodo.25699798}} (January 2027).

\bibitem{o1weil}
M.-T.~Vo,
\href{https://hexagonmath.org/abs/2701.03290}{\emph{Prime-Side Weil Positivity and Hilbert--P\'olya Operators from a Binary-Dilation Bound}},
Hexagon \texttt{2701.03290} (January 2027).

\bibitem{leanrepo}
M.-T.~Vo,
\href{https://doi.org/10.5281/zenodo.25677018}{\emph{Lean~4 Formalization of Intrinsic Hilbert--P\'olya Operators (\texttt{hilbert-polya-lean})}},
Zenodo concept DOI \texttt{10.5281/zenodo.25677018} (2026--2027).

\end{thebibliography}
\end{document}